\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs,array}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{table}{Table}{Tables}
\Crefname{table}{Table}{Tables}
\crefname{equation}{}{}
\Crefname{equation}{}{}

\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\pot}{pot}
\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\spn}{span}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\tn}[1]{\lVert#1\rVert}
\newcommand{\rep}[2]{\langle#1\rangle_{#2}}   
\newcommand{\Om}{\Omega}                        
\newcommand{\cK}{\mathcal K}                    
\newcommand{\cR}{\mathcal R}                    
\newcommand{\cC}{\mathcal C}
\newcommand{\cG}{\mathcal G}                    
\newcommand{\cN}{\mathcal N}

\newcommand{\cD}{\mathcal D}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}

\newcommand{\cT}{\mathcal T}

\newcommand{\cV}{\mathcal V}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\GG}{\mathbb G}                     

\newcommand{\gau}{\mathfrak g}
\newcommand{\LD}[1]{\cite[#1]{VineDuplex}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\allowdisplaybreaks[1]
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\leanfolder}{\leanname{even-plexes/lean}}
\newcommand{\leanabstract}{Both theorems have been verified in Lean~4.}
\newcommand{\leanavailability}{The code is in the folder \leanfolder{} of the repository \leanrepository. It contains $652$ files with about $85\,700$ lines. Besides the $101$ files written for this article there are $251$ files of the published development of~\cite{VineProper}, which are unchanged, and $300$ files of that of~\cite{VineDuplex}, which are unchanged except that five auxiliary lemmas have been added to three of them.}
\newcommand{\leanaudit}{The formal statements of \cref{thm:even,thm:odd} have been compared with this text by a second AI agent, which found no discrepancy; it read the files and did not compile them. All files have been compiled in a new folder, and the axioms of the two theorems have been printed by Lean.}

\pdftrailerid{}
\hypersetup{pdftitle={Latin squares of large even order have plexes of every even degree},pdfauthor={Emma Vine},
  pdfsubject={Latin squares},pdfkeywords={Latin square, plex, duplex, transversal},pdfdisplaydoctitle=true}
\begin{document}
\title[Plexes of every even degree]{Latin squares of large even order\\ have plexes of every even degree}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 2, 2027}
\begin{abstract}
A $k$-plex in a Latin square is a set of cells that meets each row, each column and each symbol exactly $k$ times. Wanless conjectured in 2002
that every Latin square has a $k$-plex for every even $k$ up to its order. We prove this for all Latin squares of sufficiently large even order. For
odd orders we prove that, for every $b>0$ and $n\ge n_0(b)$, every Latin square of order $n$ has a $k$-plex for all even $k\le n-n^b$ and all odd $k\ge n^b$. Neither
threshold is explicit. In even order odd degrees are impossible in general. In odd order the remaining even degrees include $n-1$, where a plex is the complement of a
transversal; its existence is Ryser's conjecture. For degrees between $n^b$ and a small multiple of $n$ we start from an integral weight with some negative entries
and a positive real weight that agrees with it on a few critical linear forms. A large multiple is rounded to a nonnegative integral weight, which is then
halved exactly, many times, until its values are $0$ and $1$. Each halving exists because an integral of a product of cosines is positive. This is proved with the
Pr\'ekopa--Leindler inequality. \leanabstract
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question and the results}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols so that each symbol occurs once in each row and once in each
column. A \emph{$k$-plex} is a set of cells that meets each row, each column and each symbol exactly $k$ times. A $1$-plex is a \emph{transversal}
and a $2$-plex is a \emph{duplex}. The empty set is a $0$-plex, the whole square is an $n$-plex, and the complement of a $k$-plex is an $(n-k)$-plex.

Some squares have no transversal. The addition table of $\Z_n$ has none when $n$ is even, and for the same reason it has no $k$-plex for any odd
$k$. For even $k$ no obstruction is known. In 2002 Wanless~\cite{Wanless} conjectured that every Latin square has a $k$-plex for every even $k$ up to
its order. We prove this when the order is even and large.

\begin{theorem}\label[theorem]{thm:even}
There is an integer $n_0$ such that every Latin square of even order $n\ge n_0$ has a $k$-plex for every even integer $k$ with $0\le k\le n$.
\end{theorem}

For odd orders we obtain all degrees except a few at one end, which depends on the parity of the degree.

\begin{theorem}\label[theorem]{thm:odd}
For every real $b>0$ there is an integer $n_0(b)$ such that every Latin square of odd order $n\ge n_0(b)$ has
\begin{enumerate}
\item[(i)] a $k$-plex for every even integer $k\ge0$ with $k\le n-n^b$,
\item[(ii)] a $k$-plex for every odd integer $k\le n$ with $k\ge n^b$.
\end{enumerate}
\end{theorem}

The thresholds do not depend on the square or on $k$. Nothing is assumed about the square. We do not compute $n_0$ or $n_0(b)$. The two parts of \cref{thm:odd} are equivalent,
since for odd $n$ the complement of a plex of even degree has odd degree.

\subsection{Why the restrictions}\label{sec:restrictions}
Let $n$ be even and let $S$ be a $k$-plex in the addition table of $\Z_n$. For the cell in row $x$ and column $y$ the element
$x+y-(x+y)$ of $\Z_n$ is $0$. Sum over the cells of $S$. Each row, column and symbol occurs $k$ times, so $k\cdot\frac{n(n-1)}2\equiv0\pmod n$, and $k$ is even.
This is the classical obstruction, see~\cite[Theorem~7]{Wanless}. So in even order \cref{thm:even} contains all degrees that occur in every square. Other
squares have some odd degrees and not others: for every even $n>2$ Egan and Wanless~\cite{EW} constructed a Latin square of order $n$ that has no $k$-plex for any odd
$k<\lfloor n/4\rfloor$.

Let $n$ be odd. The complement of an $(n-1)$-plex is a transversal. So a theorem covering all even degrees in all large odd orders would contain the existence of transversals in these squares.
This is Ryser's conjecture, which is open. Montgomery~\cite{M} proved that every Latin square of large order $n$ has $n-1$ cells in different rows and columns and with different symbols. We do not
know how to use such almost complete transversals here, and we leave the even degrees between $n-n^b$ and $n$ open.

\subsection{What was known}\label{sec:known}
\emph{The conjectures.} Rodney conjectured that every Latin square of order at least two has a duplex. For the history of this attribution see Wanless~\cite{WanlessSurvey}, Egan and
Wanless~\cite{EWpart} and Halasz~\cite[Section~1.4]{Halasz}. The statement for every even $k$ appears in the abstract of~\cite{Wanless}, and Halasz~\cite[Conjecture~1.4]{Halasz} attributes it to Rodney as well. In~\cite{Wanless} Wanless also
conjectured that the cells of every square of even order can be partitioned into duplexes, and those of every square of odd order into duplexes and one
transversal~\cite[Conjectures~2 and~3]{Wanless}. Taking unions one would get plexes of all even degrees. We do not prove these partition conjectures, even for large orders.

\emph{Special squares.} Wanless verified the conjectures up to order $8$~\cite{Wanless}, and Egan and Wanless~\cite{EWpart} up to order $9$. In the multiplication table of a finite
group there are plexes of all even degrees, by~\cite[Theorems~4 and~7]{Wanless} and the Hall--Paige theorem. That theorem was proved by Wilcox, Evans and Bray. According to the introduction of~\cite{BCCSZ},
Wilcox~\cite{Wilcox} reduced it to simple groups and settled the groups of Lie type except the Tits group, Evans~\cite{Evans} settled the Tits group and the sporadic groups except $J_4$, and the last case, announced by Bray, is written up in~\cite{BCCSZ}.
For groups of large order, an asymptotic formula for the number of transversals is given in~\cite{EMM}. Almost every Latin square can be partitioned into
transversals, by Bowtell and Montgomery~\cite{BM}, and therefore has plexes of all degrees.

\emph{All large squares.} For arbitrary large squares the following was known. In~\cite{VineProper} we found $k$-plexes for $\alpha n\le k\le(1-\alpha)n$, for every fixed $\alpha>0$, where $k$ has to be even if $n$ is even.
In~\cite{VineDuplex} we found a duplex. Both articles are preprints. Their main theorems have been verified in Lean, but they have not been refereed. We use them here. We have found no earlier theorem that gives an exact $k$-plex in every large square
for a fixed $k>2$, or for $k$ between a constant and a small multiple of $n$. For every fixed $r$, sets of $rn-1$ cells that meet each row, column and symbol at most $r$ times were found in every large square in~\cite[Corollary~1.4]{VineCount}.

\emph{Relaxations.} Pula~\cite[Theorem~3]{Pula} gave an integral weight on the cells of any Latin square whose sum is $2$ on every row, column and symbol. It is our starting point. Halasz~\cite[Theorem~4.3]{Halasz} found, for fixed $k$ and large
$n$, sets of cells that meet every row and column $k$ times and every symbol at most $k+1$ times. Alon, Haxell, Milojevi\'c and Verstra\"ete~\cite{AHMV} obtained all degrees in
$\{k,k+1,k+2\}$ in a general hypergraph setting. We do not know how to deduce exact degrees from such results.

\subsection{The idea of the proof}\label{sec:idea}
We call the rows, columns and symbols \emph{letters}. A cell is a set of three letters. A $k$-plex is a function on the cells with values $0$ and $1$
and with sum $k$ at every letter. The new part of the proof concerns degrees $k$ between $n^b$ and a small multiple of $n$. \Cref{fig:steps} shows its steps, which are explained below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
  bx/.style={draw,rounded corners=2pt,align=flush center,font=\footnotesize,inner sep=4pt,minimum height=1.45cm},
  lb/.style={font=\footnotesize,align=center}]
 \node[bx,text width=3.1cm] (a) at (0,0) {$q$ integral, with signs\\ $p>0$ real\\ same sums and moments};
 \node[bx,text width=2.5cm] (b) at (4.45,0) {$w_J\ge0$ integral,\\ close to $2^Jp$};
 \node[bx,text width=2.5cm] (c) at (8.75,0) {$w_{j_0}$, bounded\\ values};
 \node[bx,text width=2.1cm] (d) at (12.75,0) {$w_0\in\{0,1\}$:\\ a $k$-plex};
 \draw[->] (a)--(b);
 \draw[->] (b)--(c);
 \draw[->] (c)--(d);
 \node[lb] at (0,1.15) {selection};
 \node[lb] at (6.6,1.15) {halvings,\\ dense levels};
 \node[lb] at (10.85,1.15) {halvings,\\ sparse levels};
 \node[lb] at (0,-1.1) {sum $k$};
 \node[lb] at (4.45,-1.1) {sum $2^Jk$};
 \node[lb] at (8.75,-1.1) {$8n<2^{j_0}k\le16n$};
 \node[lb] at (12.75,-1.1) {sum $k$};
\end{tikzpicture}
\caption{The steps for $n^b\le k\le n/256$. The last line gives the sums at the letters. At the dense levels $w_j$ stays within a bounded distance of a multiple of a fixed positive weight. At the sparse levels one follows the sets of cells on which the weights are odd.}\label{fig:steps}
\end{figure}

\emph{Two weights.} For a cell $f$ let $\Phi_f(e)=\card{e\cap f}$ for $e\ne f$ and $\Phi_f(f)=3-n$. This is Pula's weight. It has sum $2$ at every letter. A sum $q$ of
$k/2$ such functions is an \emph{integral} weight with sum $k$ at every letter, but it has negative values. On the other hand there are \emph{positive real} weights $p$ with the same sums, for
instance the constant $k/n$. We choose $p$ and $q$ so that $p$ is nearly constant outside a small set of letters, and so that $p$ and $q$ have exactly the same sums
against a bounded number of integral functions on the cells, which we call \emph{moments}. Here is why moments are needed. In the table of $\Z_n$ one can assign angles to the letters so that the
angles at each cell add up to a multiple of a full turn. Such an assignment imposes a congruence on every integral weight. An arbitrary square may have assignments for which the sums at the cells are only
nearly multiples of a full turn. There are infinitely many of them, but up to small errors they are generated by few. These few provide the moments.

Since $p-q$ satisfies a system of linear equations with integral coefficients, there are, for large $J$, \emph{integral} weights $w_J\ge0$ close to $2^Jp$ such that
$w_J-2^Jq$ has all sums and all moments equal to zero.

\emph{Exact halving.} Given $w=w_j$, we want signs such that
\[
   w_{j-1}=\tfrac12\,(w_j+\text{a sum of }\mu_e\text{ signs on each cell }e)
\]
is integral and has exactly half the sums and half the moments of $w_j$. Here $\mu_e\le w_j(e)$ has the parity of $w_j(e)$. If the signs are chosen at random, then by Fourier inversion the probability of success is a positive
multiple of
\begin{equation}\label{eq:intro}
   \int\prod_e\cos(\psi_e)^{\mu_e} ,
\end{equation}
where the variables are one angle for each letter and one for each moment, and $\psi_e$ is the sum of the angles at $e$. We have to show that \eqref{eq:intro} is positive. After $J$ halvings we get a nonnegative integral
weight of sum $k$ at each letter, and we arrange that its values are $0$ and $1$.

The advantage of probabilities $\frac12$ is that the integrand in \eqref{eq:intro} is \emph{real}. If one tries to choose the cells of a $k$-plex at once, with probabilities near $k/n$, the integrand is complex. It has many peaks, and for
$k=o(n)$ their contributions have to be compared with great accuracy. This can be done when $k$ is proportional to $n$, as in~\cite{VineProper}, but the expansion around a peak has more and more relevant terms when
$k/n$ becomes small. In \eqref{eq:intro} only signs matter.

\emph{Why the sign is positive.} The integrand is large only if almost all $\psi_e$ are near multiples $\pi a_e$ of $\pi$. There its sign is that of $(-1)^{\sum_e\mu_ea_e}$. Put $u=w_j-2^jq$. This is an integral function with vanishing sums and
moments, and $u\equiv w_j\equiv\mu$ modulo $2$. So the exponent has the same parity as $\sum_eu_ea_e$. At the peaks that are generated by the chosen moments this sum is \emph{exactly} zero. Hence all these peaks are positive, and we need
not know how large they are.

\emph{The other peaks.} The remaining peaks are at a positive distance from those generated by the moments. Near such a peak the integrand is, in modulus, a product of values of the cosine, shifted by numbers $\beta_e$ which are not the values of an
additive function. By the inequality of Pr\'ekopa and Leindler, a product of even log-concave functions, integrated over a symmetric box, can only decrease if the arguments are shifted. In fact it decreases by a factor
$\exp(-\frac12\min\sum_e\mu_e(\beta_e+y(e))^2)$. So these peaks are negligible compared with the main one. We never compute the main contribution. This is important, since it is not given by the Gaussian approximation when $k=o(n)$.

\emph{Bad letters.} An angle vector of small energy may be far from a peak at a few letters. We remove these letters from the comparison and then put them back one at a time. Each costs a power of $n$, while the energy of a bad
letter gives a factor $\exp(-c\,m)$, where $m\ge n^b$ is the current degree.

\emph{Why this can be repeated.} For the next halving the new weight must again satisfy several conditions: a spectral gap, few cells between small sets of letters, large energy for all angle vectors that had large energy on the square. We follow a
decreasing sequence of sets $R_0\supseteq R_1\supseteq\cdots$ of cells, where $R_{t+1}$ consists of the cells of $R_t$ on which the new weight is odd. Every relevant linear statistic of $R_{t+1}$ is half of the statistic of $R_t$, up to a small relative error, because the exact signs
have almost the same exponential moments as independent signs. Since the statistics are always compared with the \emph{same} initial set, the errors do not accumulate.

\emph{Where the parity is used.} The number $k/2$ of terms in $q$ must be an integer. This is the only place where we use that $k$ is even. For even $n$ and odd $k$ there may be no integral weight $q$ at all, for
instance in the table of $\Z_n$. If $n$ is odd, an integral weight $q$ with the right moments exists for every $k$. This is proved in \cref{sec:odd} by an argument about sums of labels modulo an odd number.

\emph{Small and large degrees.} For degrees proportional to $n$ we quote~\cite{VineProper}. For even $k\le n^\zeta$, with a tiny absolute constant $\zeta>0$, we construct $k/2$ pairwise disjoint duplexes one after the other. This
is done by going through the proof of~\cite{VineDuplex} and checking that it can avoid the cells that have been used. Complements give the degrees above $n/2$.

\subsection{Plan}
\Cref{sec:statements} introduces the notation and states the three main steps of the middle range, which are called selection, halving and descent. The result for the middle range follows at once from them. \Cref{sec:selection} proves the selection for even
$k$, with the help of tools from~\cite{VineDuplex}. \Cref{sec:convexity} contains the consequences of the Pr\'ekopa--Leindler inequality, \cref{sec:halving} the halving lemma, and \cref{sec:descent} the descent. Small degrees are treated in \cref{sec:small}, and
odd orders in \cref{sec:odd}. \Cref{sec:end} completes the proofs and lists some questions. \Cref{sec:formal} describes the formal verification. \Cref{sec:halving,sec:descent,sec:odd} can be read independently of~\cite{VineDuplex}, except for a few quoted lemmas. \Cref{sec:small} has to be read together with that article.

\section{Notation and the three main steps}\label{sec:statements}

\subsection{Cells and letters}\label{sec:letters}
Fix a Latin square of order $n$. Its rows, columns and symbols are called \emph{letters}. They form three disjoint sets $V_1,V_2,V_3$ of size $n$, the \emph{types}, and
$V=V_1\cup V_2\cup V_3$. A \emph{cell} is the set of its row, its column and its symbol, and $\Om$ is the set of all $n^2$ cells. Two letters $v,w$ of different types lie in exactly one common cell, which we denote by
$e(v,w)$. This is the \emph{pair property}. Each letter lies in $n$ cells.

For a family $b=(b_v)_{v\in V}$ in an abelian group and a cell $e$ we write $b(e)=\sum_{v\in e}b_v$. A real function on a set of cells is called \emph{additive} if it has this form with $b\in\R^V$.
The numbers $\sum_{e\ni v}w_e$, $v\in V$, are the \emph{star sums} of a function $w$ on the cells. For a real or complex function $w$ and a family $b$
\begin{equation}\label{eq:exchange}
   \sum_{e\in\Om}w_e\,b(e)=\sum_{v\in V}b_v\sum_{e\ni v}w_e .
\end{equation}
A \emph{real gauge} is a family $\gamma\in\R^V$ that is constant on each type, where the three constants have sum $0$. Then $\gamma(e)=0$ for all cells.

For a cell $f$ put
\begin{equation}\label{eq:pula}
   \Phi_f(e)=\card{e\cap f}-n\bOne_{\{e=f\}}\qquad(e\in\Om) .
\end{equation}
This weight is due to Pula~\cite[Theorem~3]{Pula}. All its star sums are $2$: a letter $v\notin f$ lies in one common cell with each of the two letters of $f$ of other types, and if $v\in f$ then the $n$ cells containing $v$ contribute $1$ each, plus $2-n$ for the cell $f$.
For every cell $e$ we have $\sum_f\abs{\Phi_f(e)}=3(n-1)+(n-3)\le4n$.

For $X\subseteq V$ let $E_X$ be the set of cells that contain at least one letter outside $X$. The other cells have all their letters in $X$. By the pair property their number is at most $\card X^2$, and every letter lies in at most $\card X$
of them. If $f\cap X=\emptyset$ then $\Phi_f$ vanishes outside $E_X$.

We write $\ell=1+\log n$. For $a>0$ and $x\in\R$ let $\rep xa$ be the representative of $x$ modulo $a$ in $(-\frac a2,\frac a2]$. The distance of $x$ to the nearest multiple of $a$ is $\abs{\rep xa}$.

\subsection{Columns and the kernel}
\begin{definition}\label[definition]{def:columns}
Let $E$ be a set of cells and $d\ge0$. A \emph{system of $d$ columns} on $E$ consists of $\lambda_1,\dots,\lambda_d\in\R^V$, integral functions $c_1,\dots,c_d$ and real functions $\delta_1,\dots,\delta_d$ on $E$ such that
\begin{equation}\label{eq:columns}
   \lambda_i(e)=2\pi c_i(e)+\delta_i(e)\qquad(1\le i\le d,\ e\in E) .
\end{equation}
For $s\in\R^d$ we write $s\cdot\delta(e)=\sum_is_i\delta_i(e)$. The \emph{moments} of a function $w$ that vanishes outside $E$ are the numbers $\sum_{e\in E}w_ec_i(e)$. The \emph{kernel} $\cK$ is the group of all functions
$u\colon\Om\to\Z$ that vanish outside $E$ and have all star sums and all moments equal to $0$.
\end{definition}

The following simple fact is responsible for the signs in \eqref{eq:intro}.

\begin{lemma}\label[lemma]{lem:signs}
Let $u\in\cK$, and let $\kappa\in\R^V$, $t\in\R^d$, $z\in\Z^V$ and $a\colon E\to\Z$ be such that $\kappa(e)=t\cdot\delta(e)+2\pi a_e$ for $e\in E$. Then $\sum_{e\in E}u_e\,(a_e+z(e))=0$.
\end{lemma}
\begin{proof}
By \eqref{eq:exchange} the sum of $u_eb(e)$ vanishes for every family $b$. So $\sum u_ez(e)=0$, and by \eqref{eq:columns} $\sum_eu_e\delta_i(e)=\sum_eu_e\lambda_i(e)-2\pi\sum_eu_ec_i(e)=0$. Therefore
$2\pi\sum_eu_ea_e=\sum_eu_e\kappa(e)-\sum_it_i\sum_eu_e\delta_i(e)=0$.
\end{proof}

\subsection{First step: selection}
\begin{definition}\label[definition]{def:selection}
Let $0<b\le\frac12$, $C\ge1$ and $1\le k\le n$. A \emph{selection} with parameters $(b,C,k)$ and $d$ columns consists of a set $X\subseteq V$, a system of $d$ columns on $E=E_X$, a finite set $\cR\subset\R^V$ of \emph{representatives}, a real weight $p\colon\Om\to\R$ and an
integral weight $q\colon\Om\to\Z$ with the following properties.
\begin{enumerate}
\item[\textup{(S1)}] $\card X\le n^{1-b/2}$, $\card\cR\le n^C$, and $\abs{\delta_i(e)}\le n^{-b/100}$ for all $i$ and $e\in E$.
\item[\textup{(S2)}] Let $\theta\in\R^V$ and $s\in[-\frac12,\frac12]^d$ be such that $\sum_{e\in E}\sin^2(\theta(e)-s\cdot\delta(e))\le n^{2-b/100}$. Then there are $\kappa\in\cR$, $\gamma\in\R^V$ constant on each type with sum of the three constants in $2\pi\Z$, $y\in\R^V$ with
$\sum_vy_v^2\le n^{1-b/300}$, and $z\in\Z^V$ such that $2\theta=\kappa+\gamma+2y+2\pi z$.
\item[\textup{(S3)}] Each $\kappa\in\cR$ is spanned or remote. It is \emph{spanned} if there is $t\in\R^d$ such that $\abs{t\cdot\delta(e)}\le\frac1{100}$ and $\kappa(e)-t\cdot\delta(e)\in2\pi\Z$ for all $e\in E$. It is \emph{remote} if
\[
   \sum_{e\in E}\Big(\tfrac12\rep{\kappa(e)}{2\pi}-s\cdot\delta(e)+y(e)\Big)^2\ge\frac{n^{1+b/100}}{Ck}\qquad\text{for all }s\in[-\tfrac12,\tfrac12]^d,\ y\in\R^V .
\]
\item[\textup{(S4)}] For all $\kappa\in\cR$ and $v\in V$, with sums over the cells $e\in E$ that contain $v$,
\[
   \Big|\sum_{e\ni v}\sin\kappa(e)\Big|\le n^{1-b/300},\qquad\sum_{e\ni v}\cos\kappa(e)\ge-n^{1-b/300} .
\]
\item[\textup{(S5)}] The weights $p$ and $q$ vanish outside $E$. All their star sums are $k$, and they have the same moments. Moreover $\frac{2k}{5n}\le p_e\le\frac{8k}{5n}$ for $e\in E$.
\end{enumerate}
\end{definition}

In words, $\cR$ represents all angle vectors of small energy, up to gauges and small displacements. The spanned representatives are those that are generated by the columns, and the others are at a definite distance from them. Note that (S3) asks for \emph{exact} equality in the
spanned case, and (S5) for exact equality of the moments.

\begin{proposition}[Selection]\label[proposition]{prop:selection}
For every $b\in(0,\frac12]$ there are $d_0$ and $n_0$ such that the following holds for $n\ge n_0$ and every integer $k$ with $n^b\le k\le n$. If $k$ is even or $n$ is odd, then every Latin square of order $n$ has a selection with parameters $(b,2,k)$ and at most $d_0$ columns.
\end{proposition}

The proof is in \cref{sec:selection} for even $k$, and it is completed in \cref{sec:odd} for odd $n$.

\subsection{Second step: halving}\label{sec:coins}
Let a system of columns on $E$ be given, and let $\mu\colon\Om\to\Z_{\ge0}$ vanish outside $E$. For each cell $e$ we take $\mu_e$ signs $\varepsilon_{e,1},\dots,\varepsilon_{e,\mu_e}\in\{1,-1\}$ and put $T_e=\sum_i\varepsilon_{e,i}$. So $T_e\equiv\mu_e\pmod2$ and $\abs{T_e}\le\mu_e$. The family $\varepsilon$
is called \emph{exact} if $T\in\cK$. If there are exact families, let $\Prob_*$ and $\E_*$ refer to a uniformly random one.

\begin{definition}\label[definition]{def:good}
Let $b>0$, $C\ge1$, $A>0$, $\eta>0$, $m>0$, and let $\cR\subset\R^V$ be finite. Let $\mu,R\colon\Om\to\Z_{\ge0}$. The pair $(\mu,R)$ is \emph{good of order $m$}, with constants $(b,C,A,\eta)$, if the following holds.
\begin{enumerate}
\item[\textup{(G1)}] $R\le\mu$, $\mu$ vanishes outside $E$, and $\sum_{e\ni v}\mu_e\le Cm$, $\sum_{e\ni v}R_e\ge m/C$ for all $v\in V$.
\item[\textup{(G2)}] If $\theta\in\R^V$, $s\in[-\frac12,\frac12]^d$ and $\sum_{e\in E}\sin^2(\theta(e)-s\cdot\delta(e))>n^{2-b/100}$, then $\sum_eR_e\sin^2(\theta(e)-s\cdot\delta(e))\ge An\ell$.
\item[\textup{(G3)}] If $S,S'\subseteq V$, $\card{S'}\le An^{1-b/300}$ and $\card{S'}\le n^{b/1000}\card S$, then $\sum\mu_{e(v,w)}\le\eta m\card S$, where the sum is over the pairs $(v,w)\in S\times S'$ of letters of different types.
\item[\textup{(G4)}] For every $y\in\R^V$ there is a real gauge $\gamma$ with $m\sum_v(y_v-\gamma_v)^2\le C\sum_eR_e\,y(e)^2$.
\item[\textup{(G5)}] $\sum_{e\ni v}R_e\sin^2(\frac12\kappa(e)+x)\ge\frac mC\sin^2x-\eta m$ for all $\kappa\in\cR$, $v\in V$ and $x\in\R$.
\item[\textup{(G6)}] If $\kappa\in\cR$ is not spanned, $s\in[-\frac12,\frac12]^d$ and $y\in\R^V$, then
\[
   \sum_eR_e\Big(\tfrac12\rep{\kappa(e)}{2\pi}-s\cdot\delta(e)+y(e)\Big)^2\ge n^{b/200} .
\]
\end{enumerate}
\end{definition}

The number $m$ is the order of magnitude of the degrees. The lower bounds are formulated for the smaller function $R$, because $R$ will be easier to control than $\mu$.

\begin{theorem}[Halving]\label[theorem]{thm:halving}
For all $b\in(0,1]$, $d\ge0$ and $C\ge1$ there are constants $A,\eta>0$, $Q\ge0$, $C_1\ge1$ and $n_0$ such that the following holds for $n\ge n_0$ and every Latin square of order $n$. Let a system of $d$ columns on a set $E$ of cells and a finite set $\cR\subset\R^V$ be given such
that $\abs{\delta_i}\le n^{-b/100}$ on $E$, $\card\cR\le n^C$, and \textup{(S2)} holds. Let $n^b\le m\le Cn$, and let $(\mu,R)$ be good of order $m$ with constants $(b,C,A,\eta)$. Suppose that there is $u\in\cK$ with $u_e\equiv\mu_e\pmod2$ for all $e$. Then there are exact
families of signs, and
\begin{equation}\label{eq:coins}
   \E_*\exp\Big(\sum_ex_eT_e\Big)\le\exp\Big(Q\ell+C_1\sum_e\mu_ex_e^2\Big)\qquad\text{if all }\abs{x_e}\le\frac1{C_1} .
\end{equation}
If moreover $\mu\le2$, then
\begin{equation}\label{eq:paritybound}
   \E_*\exp\Big(\sum_ex_e(T_e^2-\mu_e)\Big)\le\exp\Big(Q\ell+C_1\sum_e\mu_ex_e^2+\frac{C_1}m\sum_e\mu_e\abs{x_e}\Big)\qquad\text{if all }\abs{x_e}\le\frac1{C_1} .
\end{equation}
\end{theorem}

Without the term $Q\ell$, \eqref{eq:coins} is the usual bound for independent signs. Conditioning on exactness costs at most a power of $n$. In \eqref{eq:paritybound}, $T_e^2-\mu_e$ is $0$ if $\mu_e\le1$. If $\mu_e=2$ it is $2$ or $-2$, according to whether the two signs agree. The theorem is proved in \cref{sec:halving}.

\subsection{Third step: descent}
\begin{proposition}[Descent]\label[proposition]{prop:descent}
For all $b\in(0,\frac12]$, $C\ge1$ and $d_0$ there is $n_0$ such that the following holds for $n\ge n_0$. If a Latin square of order $n$ has a selection with parameters $(b,C,k)$ and at most $d_0$ columns, where $n^b\le k\le n/256$, then it has a $k$-plex.
\end{proposition}

The proof, in \cref{sec:descent}, starts from a multiple $2^Jp$ and applies \cref{thm:halving} $J$ times. The parity of $k$ plays no role in it.

\subsection{The middle range}
For degrees proportional to $n$ we use the following theorem.

\begin{theorem}[{\cite[Theorem~1.1]{VineProper}}]\label[theorem]{thm:dense}
For every $\alpha\in(0,\frac12)$ there is $n_0(\alpha)$ such that for $n\ge n_0(\alpha)$ every Latin square of order $n$ has a $k$-plex for every integer $k$ with $\alpha n\le k\le(1-\alpha)n$ if $n$ is odd, and for every even $k$ in this range if $n$ is even.
\end{theorem}

\begin{theorem}\label[theorem]{thm:middle}
For every $b>0$ there is $n_0(b)$ such that the following holds for $n\ge n_0(b)$ and every integer $k$ with $n^b\le k\le\frac n2$. If $k$ is even or $n$ is odd, then every Latin square of order $n$ has a $k$-plex.
\end{theorem}
\begin{proof}[Proof from \cref{prop:selection,prop:descent,thm:dense}]
We may assume $b\le\frac12$. If $k\ge n/256$ use \cref{thm:dense} with $\alpha=\frac1{256}$. Otherwise \cref{prop:selection} gives a selection with parameters $(b,2,k)$ and at most $d_0(b)$ columns, and \cref{prop:descent} gives a $k$-plex.
\end{proof}

\subsection{The order of the constants}\label{sec:constants}
The constants are chosen in this order. First $b$ is given, with $0<b\le\frac12$. Then $d_0=\lceil100/b\rceil$ is chosen in \cref{sec:selection}, and the constant $C=2$ of the selection is fixed. In \cref{sec:descent} we apply \cref{thm:halving} with $C_{\mathrm H}=\max(C,128)$ in place of $C$, and with each
$d\le d_0$. This determines $A$ and $\eta$, and then $Q$ and $C_1$. Since there are finitely many $d$, we can use the same four constants for all of them: conditions (G2) and (G3) become stronger if $A$ increases and $\eta$ decreases, (G5) becomes stronger if $\eta$ decreases, and the bounds \eqref{eq:coins} and \eqref{eq:paritybound} become weaker if $Q$ and $C_1$
increase. Finally $n_0$ is chosen. The number $J$ of halvings depends on the square, and no bound for it is needed. Each statement that holds ``for large $n$'' is uniform in the square and in $k$. \Cref{tab:sizes} lists the powers of $n$ that occur. The letter $C$ also denotes constants that may change from line to line, and which
depend only on the constants fixed before.

\begin{table}[ht]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Size & Role \\
\midrule
$k$ & $\ge n^b$ & degree of the plex \\
$\card X$ & $\le n^{1-b/2}$ & letters removed in the selection \\
$d$ & $\le\lceil100/b\rceil$ & number of columns, that is, of moments \\
$\delta_i$ & $\le n^{-b/100}$ & errors of the columns \\
low energy & $n^{2-b/100}$ & angle vectors represented by $\cR$, see (S2) \\
displacement & $n^{1-b/300}$ & square distance to a representative, see (S2) \\
distance of remote points & $n^{1+b/100}/(Ck)$ & on $E$, see (S3) \\
distance of remote points & $n^{b/200}$ & on $R$, after halvings, see (G6) \\
growth of the sets of bad letters & $n^{b/1000}$ & see (G3) \\
$\epsilon$ & $n^{-b/1000}$ & relative error of one halving, \cref{sec:descent} \\
$r$ & $1/40$ & size of the local box, \cref{sec:halving} \\
\midrule
$\omega$ & $b/100$ & unit of the exponents in \cref{sec:selection} \\
$r_1$ & $n^{-5\omega}$ & distance of a new phase to the span of the columns \\
$r_0$ & $n^{-3\omega}$ & maximum of the lifts in the list \\
$T_0$ & $n^{1+\omega}/k$ & energy threshold for new phases \\
$\tau$ & $(k/n)\,n^{-5\omega}$ & threshold for heavy centres \\
\bottomrule
\end{tabular}
\medskip
\caption{Sizes, for fixed $b$.}\label{tab:sizes}
\end{table}

\section{Selection}\label{sec:selection}

In this section we prove \cref{prop:selection} for even $k$. We collect a list of angle vectors with small sums at the cells, extract a bounded number of columns from it, and construct the two weights. The strategy is that of~\cite[Section~6]{VineDuplex}. The
situation is simpler here, since all letters except a few remain present in many cells.

Angles are now measured in turns, that is, in $\T=\R/\Z$. We return to radians in \cref{sec:selectionend}. For $t\in\T$ let $\tn t$ be the distance to $0$. We fix $b\in(0,\frac12]$ and $k\ge n^b$, and we put
\[
 \omega=\tfrac b{100},\quad r_1=n^{-5\omega},\quad r_0=n^{-3\omega},\quad T_0=\frac{n^{1+\omega}}k,\quad\tau=\frac kn\,n^{-5\omega},\quad d_0=\Big\lceil\frac{100}b\Big\rceil .
\]
Constants $C$ depend only on $b$.

\subsection{Tools}\label{sec:tools}
A \emph{phase} is an element $\theta$ of $\T^V$. A \emph{gauge} is a phase that is constant on each type, with constants of sum $0$. Two phases $\theta,\theta'$ are \emph{near} if there is a gauge $\gau$ with $\sum_v\tn{\theta_v-\theta'_v-\gau_v}^2<3n/10^4$.

Let $X\subseteq V$ with $\card X\le n^{1-b/2}$ and $E=E_X$. For a real function $z$ on $E$ we write $\norm z_1=\sum_{e\in E}\abs{z_e}$ and $\norm z_\infty=\max_E\abs{z_e}$. A \emph{lift} of a phase $\theta$ is a real function $z$ on $E$ with $z_e\equiv\theta(e)$ modulo $1$. It is \emph{small} if $\norm z_\infty\le\frac1{100}$. The
\emph{cost} of $\theta$ is $\cost_E(\theta)=\sum_{e\in E}\tn{\theta(e)}$. Put
\[
   \cN_E(z)=\min_{a\in\R^V}\sum_{e\in E}\abs{z_e-a(e)} .
\]
This is a seminorm, which vanishes exactly on the additive functions on $E$. It decreases if $X$ grows.

We quote some facts from \LD{Section~3}. In the terminology of \LD{Definition~3.1} the triple $(E,V,1)$ is $1$-dense for large $n$, because each star loses at most $\card X\le\frac n{10}$ cells. If all letters are declared hot, then $E$ has defect at most $n^{-b}$, since $\card{\Om\setminus E}\le\card X^2$.

\begin{enumerate}
\item[(F1)] \LD{Lemma~3.2 and (3.2)} For every real function $z$ on $E$ there is $\pot z\in\R^V$, depending linearly on $z$, such that $\pi z:=z-(\pot z)(\cdot)$ has all star sums $0$ on $E$. The map $\pi$ is the orthogonal projection of $\R^E$ whose kernel consists of the additive functions. There is an
absolute constant $P_0$ with
\[
 \norm{\pot z}_\infty\le P_0\norm z_\infty,\quad\sum_v\abs{(\pot z)_v}\le\frac{P_0}n\norm z_1,\quad\norm{\pi z}_\infty\le P_0\norm z_\infty,\quad\norm{\pi z}_1\le P_0\norm z_1 .
\]
If $a\in\R^V$ and $a(e)=0$ for all $e\in E$, then $a$ is a real gauge.
\item[(F2)] \LD{Lemma~3.3 and the remark after Lemma~3.3} There are absolute constants $C_2$ and $\delta_*>0$ such that, if $n^{-b}\le\delta\le\delta_*$, $\cost_E(\theta)\le\delta n^2$ and $\theta$ is near $0$, then there is a gauge $\gau$ with $\sum_v\tn{\theta_v-\gau_v}^2\le C_2\delta n$.
\item[(F3)] \LD{Lemma~3.4} Let $0<c\le b$. There is $C(c)$ such that for large $n$ any family of pairwise not near phases of cost at most $n^{2-c}$ has at most $C(c)\,n$ members.
\item[(F4)] \LD{Lemma~3.5, consequence (a)} If two near phases have small lifts $z$ and $z'$ on $E$, then $z-z'$ is additive, so $\pi z=\pi z'$. In particular, a small lift of a phase near $0$ is additive.
\end{enumerate}

By (F2), for every fixed $c>0$ and large $n$, nearness is an equivalence relation on the phases of cost at most $n^{2-c}$. Indeed, suppose $\theta$ is near $\theta'$ and $\theta'$ is near $\theta''$. Then the corresponding square distances up to gauges are at most $Cn^{1-c}$, and so is the one between $\theta$ and $\theta''$. We also use the duality
\begin{equation}\label{eq:duality}
  \cN_E(z)=\max\Big\{\sum_{e\in E}g_ez_e:\ \norm g_\infty\le1,\ \text{all star sums of }g\text{ are }0\Big\}
\end{equation}
and the bound $\norm{\pi z}_1\le P_0\cN_E(z)$, which follows from (F1) applied to $z-a(\cdot)$ with an optimal $a$.

\begin{lemma}\label[lemma]{lem:discrete}
For large $n$ the following holds. If $z$ is a lift on $E$ of some phase and $\cN_E(z)\le n^{-2}$, then $z$ is additive.
\end{lemma}
\begin{proof}
Subtract an optimal additive function. We may thus assume $\norm z_1\le n^{-2}$. Then $z$ is still a lift of some phase $\psi$. Suppose that $z$ is not additive. The functions $jz$ with integers $0\le j\le n^{3/2}$ are lifts of the phases $j\psi$. They and their differences are small, and the differences of distinct ones are not
additive. By (F4) these phases are pairwise not near. Their cost is at most $n^{-1/2}$. This contradicts (F3).
\end{proof}

\subsection{Lists and columns}
A \emph{list} on $E$ consists of phases $\varphi_1,\dots,\varphi_L$ with lifts $\delta_1,\dots,\delta_L$ on $E$ such that for every $j$
\begin{enumerate}
\item[(L1)] $\norm{\delta_j}_\infty\le r_0$,
\item[(L2)] $\varphi_j$ is not near any combination $\sum_{i<j}\varepsilon_i\varphi_i$ with $\varepsilon_i\in\{0,1,-1\}$,
\item[(L3)] there are $x\in\R^{j-1}$ and $a\in\R^V$ with $\abs{\delta_j(e)-\sum_{i<j}x_i\delta_i(e)-a(e)}\le r_1$ for all $e\in E$.
\end{enumerate}
The combinations $\sum_{i\le L}\varepsilon_i\varphi_i$ with $\varepsilon_i\in\{0,1,-1\}$ are called \emph{words}. If $X$ is enlarged, a list remains a list after restriction of the lifts.

\begin{lemma}\label[lemma]{lem:length}
For large $n$ every list on $E$ has $L<4\log n$.
\end{lemma}
\begin{proof}
Otherwise consider the first $L'=\lceil4\log n\rceil$ phases. The $2^{L'}$ combinations with coefficients $0$ and $1$ are pairwise not near: if $j$ is the last index where two of them differ, then up to sign the difference is $\varphi_j$ minus a combination as in (L2). Their cost is at most $L'r_0n^2\le n^{2-2\omega}$. But $2^{L'}\ge n^{2.7}$, contrary to (F3).
\end{proof}

\begin{lemma}\label[lemma]{lem:columns}
For large $n$ the following holds. Given a list on $E$, put $v_j=\pi\delta_j$. There are $d\le d_0$ and linearly independent functions $w_1,\dots,w_d$ in the group generated by $v_1,\dots,v_L$ that span the same real space as $v_1,\dots,v_L$, with $\norm{w_i}_\infty\le n^{-4\omega}$.
\end{lemma}
\begin{proof}
By (L3) and (F1) $v_j=\sum_{i<j}x_iv_i+\eta_j$ with $\norm{\eta_j}_\infty\le P_0r_1$. We go through $j=1,\dots,L$ and construct a family $w_1,w_2,\dots$ with $\norm{w_i}_\infty\le(\frac32)^iP_0r_1$. Suppose that $w_1,\dots,w_{d'}$ span the same space as $v_1,\dots,v_{j-1}$. If $v_j$ belongs to this space, do nothing. Otherwise
write $\sum_{i<j}x_iv_i=\sum_i\xi_iw_i$, let $[\xi_i]$ be an integer nearest to $\xi_i$, and put
\[
   w_{d'+1}=v_j-\sum_{i\le d'}[\xi_i]w_i=\sum_{i\le d'}(\xi_i-[\xi_i])w_i+\eta_j .
\]
Then $\norm{w_{d'+1}}_\infty\le P_0r_1\big(1+\frac12\sum_{i\le d'}(\frac32)^i\big)\le(\frac32)^{d'+1}P_0r_1$. The new function is in the group generated by the $v_i$, and it is not in the span of the previous ones.

It remains to see that $d'$ never exceeds $d_0$. Suppose there are $w_1,\dots,w_{d_0}$. They are bounded by $n^{-4.9\omega}$. Each $v_j$ is a lift of $\varphi_j-\pot\delta_j$, where the real vector is reduced modulo $1$. So every integral combination of the $w_i$ is a lift of a phase. Consider the combinations $\sum a_iw_i$ with integers $0\le a_i<n^{2\omega}$. They and their differences are bounded
by $n^{-2\omega}$. The differences of distinct ones have star sums $0$ and are not zero, so they are not additive. By (F4) the corresponding phases are pairwise not near. Their cost is at most $n^{2-2\omega}$, and their number is at least $n^{2\omega d_0}\ge n^2$. This contradicts (F3).
\end{proof}

We call $w_1,\dots,w_d$ the \emph{columns} of the list on $E$. For $s\in\R^d$ put $s\cdot w=\sum s_iw_i$. We fix one choice of the columns for each list and each $X$.

\subsection{The final state}
We now enlarge $X$ and the list step by step. We start with $X=\emptyset$ and the empty list. There are two operations. Recall that the cells of $E_X$ are those with a letter outside $X$.

\smallskip
\emph{Extension.} This is possible if there are a phase $\kappa$ that is not near any word, a lift $z$ of $\kappa$ on $E_X$, and $s\in[-\frac12,\frac12]^d$ with
\begin{equation}\label{eq:extension}
    \sum_{e\in E_X}\big(z_e-2s\cdot w(e)\big)^2\le T_0 .
\end{equation}
Add to $X$ all three letters of every cell with $\abs{z_e-2s\cdot w(e)}>r_1$. Then these cells no longer belong to $E_X$. Put $\varphi_{L+1}=\kappa$, and let $\delta_{L+1}$ be the restriction of $z$. We have $\abs{z}\le d_0n^{-4\omega}+r_1\le r_0$ on the new $E_X$, and (L3) holds because each $w_i$ is a real combination of the $\delta_j$ up to an additive function. So we have a list again. At most
$3T_0/r_1^2=3n^{1+11\omega}/k$ letters are added.

\smallskip
\emph{Test.} Let $L\ge1$. Put $\nu=n^{-100(1+\lceil\log n\rceil)}$ and
\[
   \cN_X(x)=\cN_{E_X}\Big(\sum_jx_j\delta_j\Big)+\nu\norm x_\infty\qquad(x\in\R^L) .
\]
This is a norm on $\R^L$. Let $X_\circ$ be the current set $X$. Choose $x^1,\dots,x^L$ in the unit ball of $\cN_{X_\circ}$ with maximal $\abs{\det(x^1,\dots,x^L)}$. By replacing one of these vectors we see that
\begin{equation}\label{eq:coordinates}
    x=\sum_ic_ix^i\quad\text{with}\quad\abs{c_i}\le\cN_{X_\circ}(x)\qquad(x\in\R^L) .
\end{equation}
For each $i$ let $y^i$ be $\sum_jx^i_j\delta_j$ minus an optimal additive function on $E_{X_\circ}$. So $\sum_{E_{X_\circ}}\abs{y^i_e}\le1$. A cell $f$, considered as a centre of \eqref{eq:pula}, is called \emph{heavy} if
\[
   \Lambda_f:=\sum_i\sum_{e\in E_{X_\circ}}\abs{\Phi_f(e)}\,\abs{y^i_e}>\tau .
\]
As $\sum_f\abs{\Phi_f(e)}\le4n$, we have $\sum_f\Lambda_f\le4nL$, and there are at most $4nL/\tau$ heavy cells. Add to $X$ all letters that lie in more than $n^{1-4\omega}$ heavy cells. There are at most $12Ln^{4\omega}/\tau=12Ln^{1+9\omega}/k$ of them.

\smallskip
\emph{Procedure.} If an extension is possible, make one. Otherwise make a test if none has been made for the current list, or if, with $X_\circ$ from the last test,
\begin{equation}\label{eq:restart}
   \cN_X(x)<\frac1{2L}\cN_{X_\circ}(x)\qquad\text{for some }x\in\R^L .
\end{equation}
If neither operation is called for, stop.

\begin{lemma}\label[lemma]{lem:procedure}
For large $n$ the procedure stops after at most $C(\log n)^4$ operations, and $\card X\le n^{1-b/2}$ throughout.
\end{lemma}
\begin{proof}
We show the bound on $\card X$ by induction on the number of operations. As long as it holds, \cref{lem:length,lem:columns} apply. There are fewer than $4\log n$ extensions. Consider the tests between two extensions. If \eqref{eq:restart} holds for $x=\sum c_ix^i$, then $\cN_{X_\circ}(x)\le\sum\abs{c_i}$, so some $\abs{c_i}>2\cN_X(x)$.
Replace $x^i$ by $x/\cN_X(x)$. All vectors are in the unit ball of $\cN_X\le\cN_{X_\circ}$, and the determinant has more than doubled. So the maximal determinant at least doubles from one test to the next. Since $\nu\norm x_\infty\le\cN_X(x)\le n^3\norm x_\infty$, it is always between $n^{-3L}$ and $L!\,\nu^{-L}$. So there are at most $C(\log n)^3$
tests for each list. By the counts above each operation adds at most $n^{1+12\omega}/k\le n^{1-0.88b}$ letters. The number of letters stays below $C(\log n)^4n^{1-0.88b}\le n^{1-b/2}$, also after the next operation.
\end{proof}

From now on $X$, $E=E_X$, the list and the columns $w_1,\dots,w_d$ refer to the final state. Let $\GG$ be the set of all cells $f$ with $f\cap X=\emptyset$ that were not heavy in the last test. If the list is empty, let $\GG$ consist of all cells $f$ with $f\cap X=\emptyset$.

\begin{proposition}\label[proposition]{prop:final}
For large $n$ the final state has the following properties.
\begin{enumerate}
\item[(i)] If a phase $\kappa$ has a lift $z$ on $E$ with \eqref{eq:extension} for some $s\in[-\frac12,\frac12]^d$, then $\kappa$ is near a word.
\item[(ii)] $n^2(1-n^{-3\omega})\le\card\GG\le n^2$, and each letter outside $X$ lies in at least $n(1-n^{-3\omega})$ cells of $\GG$.
\item[(iii)] For $f,g\in\GG$ and every $z\in\spn(\delta_1,\dots,\delta_L)$
\[
   \Big|\sum_{e\in E}\big(\Phi_f(e)-\Phi_g(e)\big)z_e\Big|\le8L\,\tau\,\cN_E(z) .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) holds since no extension is possible. For (ii), at most $n\card X$ cells meet $X$, and a letter $v\notin X$ lies in at most $\card X$ of them. At most $4nL/\tau\le16(\log n)n^{2+5\omega}/k$ cells are heavy, and $v$ lies in at most $n^{1-4\omega}$ heavy cells. Use $\card X\le n^{1-50\omega}$ and $k\ge n^{100\omega}$.

(iii) Let $z=\sum x_j\delta_j$. We claim that there is $x'\in\R^L$ such that
\begin{equation}\label{eq:antecedent}
   \sum_j(x_j-x_j')\delta_j\text{ is additive on }E\qquad\text{and}\qquad\cN_X(x')\le2\cN_E(z) .
\end{equation}
This is \LD{Lemma~6.3} in our situation. Let $N$ be the space of all $y\in\R^L$ for which $\sum y_j\delta_j$ is additive, and let $x'$ be the orthogonal projection of $x$ to $N^\perp$. It suffices to show $\cN_E(\sum x'_j\delta_j)\ge n^{-8L-5}\norm{x'}_\infty$, since $8L+5\le100(1+\lceil\log n\rceil)$. Suppose this fails. Then $x'\ne0$, and we may
assume $\norm{x'}_\infty=1$. By Dirichlet's theorem there are an integer $1\le j\le n^{8L}$ and $a\in\Z^L$ with $\norm{jx'-a}_\infty\le n^{-8}$. Then $\sum_ia_ix'_i\ge j\sum_i(x_i')^2-Ln^{-8}>0$, so $a\notin N$. But $\cN_E(\sum a_i\delta_i)\le j\,\cN_E(\sum x_i'\delta_i)+Ln^{-8}n^2<n^{-2}$. Since $\sum a_i\delta_i$ is a lift of
a phase, this contradicts \cref{lem:discrete}.

Now $\Phi_f-\Phi_g$ vanishes outside $E$ and has star sums $0$. So its sum against an additive function vanishes, and we may replace $x$ by $x'$. In \eqref{eq:coordinates} we have $x'=\sum c_ix^i$ with $\abs{c_i}\le\cN_{X_\circ}(x')\le2L\,\cN_X(x')\le4L\,\cN_E(z)$, because \eqref{eq:restart} does not hold. On $E$ the function $\sum_jx^i_j\delta_j-y^i$
is additive. Hence the left side is at most $\sum_i\abs{c_i}\sum_E(\abs{\Phi_f}+\abs{\Phi_g})\abs{y^i}\le4L\,\cN_E(z)(\Lambda_f+\Lambda_g)$. Since $f$ and $g$ are not heavy, (iii) follows. If $L=0$ there is nothing to prove.
\end{proof}

\subsection{The weights for even \texorpdfstring{$k$}{k}}\label{sec:weights}
Let $K=k/2$. \emph{This is the only place where we use that $k$ is even.} The weight
\begin{equation}\label{eq:pbar}
   \bar p=\frac k{2\card\GG}\sum_{f\in\GG}\Phi_f
\end{equation}
has star sums $k$ and vanishes outside $E$.

\begin{lemma}\label[lemma]{lem:pbar}
For large $n$ we have $\frac{0.45\,k}n\le\bar p_e\le\frac{1.55\,k}n$ for all $e\in E$.
\end{lemma}
\begin{proof}
Let $j_e\in\{1,2,3\}$ be the number of letters of $e$ outside $X$. By \cref{prop:final}(ii), $\sum_{f\in\GG}\card{e\cap f}$ is the sum of the degrees in $\GG$ of the letters of $e$, which is $n(j_e+O(n^{-3\omega}))$, and $\card\GG=n^2(1+O(n^{-3\omega}))$. So $\bar p_e=\frac k{2n}\big(j_e-\bOne_{\{e\in\GG\}}+O(n^{-3\omega})\big)$. If $e\in\GG$ then $j_e=3$. Hence
$j_e-\bOne_{\{e\in\GG\}}\in\{1,2,3\}$.
\end{proof}

\begin{lemma}\label[lemma]{lem:weights}
Let $k$ be even and let $n$ be large. There are a weight $p\colon\Om\to\R$ and an integral weight $q\colon\Om\to\Z$ that vanish outside $E$ and have star sums $k$, with $\frac{2k}{5n}\le p_e\le\frac{8k}{5n}$ on $E$ and $\sum_ep_ew_i(e)=\sum_eq_ew_i(e)$ for $i\le d$.
\end{lemma}
\begin{proof}
For $f\in\GG$ let $\Psi_f=(\sum_e\Phi_f(e)w_i(e))_{i\le d}\in\R^d$. By Carath\'eodory's theorem the mean of $\Psi_f$ over $\GG$ is a convex combination $\sum_{i=0}^d\alpha_i\Psi_{g_i}$ with $g_i\in\GG$. Choose integers $m_0,\dots,m_d$ with $\sum m_i=K$ and $\abs{m_i-K\alpha_i}\le1$, and put $q=\sum_im_i\Phi_{g_i}$. This is an integral weight with star sums $2K=k$ that
vanishes outside $E$. Let $W=\spn(w_1,\dots,w_d)$. For $z\in W$
\[
   \sum_{e\in E}(q_e-\bar p_e)z_e=\sum_{i=0}^d(m_i-K\alpha_i)\sum_{e\in E}\big(\Phi_{g_i}(e)-\Phi_{g_0}(e)\big)z_e ,
\]
because $\sum_i(m_i-K\alpha_i)=0$. Each $z\in W$ is a combination of the $\delta_j$ plus an additive function. So \cref{prop:final}(iii) bounds the modulus of the right side by $(d+1)8L\tau\cN_E(z)\le\frac kn n^{-4\omega}\cN_E(z)$.

Consider the linear form $z\mapsto\sum_E(q_e-\bar p_e)z_e$ on the space $W+\{\text{additive functions}\}\subseteq\R^E$. It vanishes on additive functions, by \eqref{eq:exchange}. So its modulus is at most $\frac knn^{-4\omega}\cN_E(z)\le\frac knn^{-4\omega}\norm z_1$ on the whole space. By the Hahn--Banach theorem there is $h\in\R^E$ with $\norm h_\infty\le\frac knn^{-4\omega}$ such that
$\sum_Eh_ez_e=\sum_E(q_e-\bar p_e)z_e$ on this space. Taking additive functions for $z$ we see that the star sums of $h$ are $0$. Extend $h$ by $0$ and put $p=\bar p+h$. The bounds for $p$ follow from \cref{lem:pbar}.
\end{proof}

\subsection{The representatives}\label{sec:reps}
Let $\cC$ be the set of phases $\Theta$ with $\sum_{e\in E}\tn{\Theta(e)}^2\le n^{2-0.9\omega}$. By Cauchy--Schwarz they have cost at most $n^{2-0.45\omega}$. Let $\theta_1,\dots,\theta_M$ be a maximal family of pairwise not near phases in $\cC$. By (F3) $M\le Cn$. We replace each $\theta_i$ by a better representative $\tilde\kappa_i$ of the same class.

\emph{Case 1: $\theta_i$ is near a word $\sum_j\varepsilon_j\varphi_j$.} Let $\tilde\kappa_i=\sum_j\varepsilon_j\varphi_j-\pot(\sum_j\varepsilon_j\delta_j)$, with the real vector reduced modulo $1$. This phase has the lift $\sum_j\varepsilon_jv_j$. By \cref{lem:columns} this lift equals $t\cdot w$ for some $t\in\R^d$. Its maximum is at most $P_0Lr_0\le n^{-2\omega}$. The potentials are
bounded by $P_0Lr_0$ as well, so $\tilde\kappa_i$ is near the word, and therefore near $\theta_i$.

\emph{Case 2: $\theta_i$ is not near a word.} On the compact set $\{\theta:\sum_v\tn{\theta_v-\theta_{i,v}}^2\le n/10^4\}$ let $\tilde\kappa$ be a minimum point of
\[
    F(\theta)=\sum_{e\in E}\big(1-\cos(2\pi\theta(e))\big) .
\]
Since $8\tn x^2\le1-\cos2\pi x\le2\pi^2\tn x^2$ and $F(\tilde\kappa)\le F(\theta_i)$, we have
\begin{equation}\label{eq:minenergy}
   \sum_{e\in E}\tn{\tilde\kappa(e)}^2\le3n^{2-0.9\omega} .
\end{equation}
The phases $\tilde\kappa$ and $\theta_i$ are near. By (F2) there is a gauge $\gau$ with $\sum_v\tn{\tilde\kappa_v-\gau_v-\theta_{i,v}}^2\le Cn^{1-0.45\omega}$. We replace $\tilde\kappa$ by $\tilde\kappa-\gau$. This does not change $F$, and we call the result $\tilde\kappa_i$. It is a minimum point of $F$ on the same set. If we change one coordinate of $\tilde\kappa_i$ arbitrarily, we
remain in this set, because $Cn^{1-0.45\omega}+\frac14\le n/10^4$. Let $v\in V$ and $Z_v=\sum_{e\in E,e\ni v}\ee^{2\pi\ii\tilde\kappa_i(e)}$. The function $x\mapsto-\Real(\ee^{2\pi\ii x}Z_v)$ on $\T$ is thus minimal at $x=0$. So $Z_v$ is real and nonnegative:
\begin{equation}\label{eq:equilibrium}
   \sum_{e\in E,\,e\ni v}\sin2\pi\tilde\kappa_i(e)=0,\qquad\sum_{e\in E,\,e\ni v}\cos2\pi\tilde\kappa_i(e)\ge0\qquad(v\in V) .
\end{equation}

\begin{lemma}\label[lemma]{lem:remote}
In Case \textup{2}, for large $n$, $s\in[-\frac12,\frac12]^d$ and $y\in\R^V$,
\[
  \sum_{e\in E}\big(\rep{\tilde\kappa_i(e)}1-2s\cdot w(e)+y(e)\big)^2>T_0 .
\]
\end{lemma}
\begin{proof}
Suppose this fails for $s$ and $y$. Then $z_e=\rep{\tilde\kappa_i(e)}1+y(e)$ is a lift of the phase $\kappa''=\tilde\kappa_i+y$, with $y$ reduced modulo $1$. By \cref{prop:final}(i) $\kappa''$ is near a word. By Cauchy--Schwarz, \eqref{eq:minenergy} and \cref{lem:columns},
\[
  \sum_{e\in E}\abs{y(e)}\le nT_0^{1/2}+2n^{2-0.45\omega}+d_0n^{2-4\omega}\le4n^{2-0.45\omega} .
\]
By (F1) $\pot$ of the additive function $y(\cdot)$ differs from $y$ by a real gauge $\gamma$, and $\sum_v\abs{y_v-\gamma_v}\le Cn^{1-0.45\omega}$. So $\sum_v\tn{y_v-\gamma_v}^2\le Cn^{1-0.45\omega}$, and $\kappa''$ is near $\tilde\kappa_i$. All phases in question have cost at most $n^{2-0.4\omega}$. Since nearness is an equivalence relation on such phases, $\theta_i$ is near a word, a contradiction.
\end{proof}

\subsection{End of the proof}\label{sec:selectionend}
\begin{proof}[Proof of \cref{prop:selection} for even $k$]
We take $X$ and $E$ from the final state and the weights $p,q$ of \cref{lem:weights}. Each column $w_i$ is a lift of a phase. Let $\tilde\lambda_i\in\R^V$ represent this phase, and put
\[
   \lambda_i=2\pi\tilde\lambda_i,\qquad\delta^*_i=2\pi w_i,\qquad c_i=\tilde\lambda_i(\cdot)-w_i .
\]
So $c_i$ is integral on $E$, and $(\lambda_i,c_i,\delta^*_i)$ is a system of columns as in \eqref{eq:columns}, where $\delta^*_i$ plays the role of $\delta_i$. Let $\cR$ consist of the vectors $\kappa_i=2\pi\rep{\tilde\kappa_i}1$, $i\le M$, where the representative is taken at each letter.

(S1) holds by \cref{lem:procedure}, by $M\le Cn\le n^2$ and by $2\pi n^{-4\omega}\le n^{-\omega}$.

(S2) Let $x_e=\theta(e)-s\cdot\delta^*(e)$ and $\sum_E\sin^2x_e\le n^{2-\omega}$. Let $\Theta=\theta/\pi$ modulo $1$. Since $\abs{\sin x}\ge2\tn{x/\pi}$, we have $\tn{\Theta(e)}\le\frac12\abs{\sin x_e}+2\abs{s\cdot w(e)}$. So
\[
   \sum_{e\in E}\tn{\Theta(e)}^2\le\tfrac12n^{2-\omega}+2d_0^2n^{2-8\omega}\le n^{2-0.9\omega},
\]
and $\Theta\in\cC$. By maximality $\Theta$ is near some $\theta_i$, or equal to it, and hence near $\tilde\kappa_i$. By (F2) there are a gauge $\gau$ and $y''\in[-\frac12,\frac12]^V$ with $\Theta_v=\tilde\kappa_{i,v}+\gau_v+y''_v$ in $\T$ and $\sum_v(y''_v)^2\le Cn^{1-0.45\omega}$. Multiply by $2\pi$ and choose real representatives. With $y=\pi y''$ we get (S2), since $Cn^{1-0.45\omega}\le n^{1-\omega/3}$.

(S3) In Case 1 we have $\kappa_i(e)\equiv t\cdot\delta^*(e)$ modulo $2\pi$, and $\abs{t\cdot\delta^*(e)}\le2\pi n^{-2\omega}\le\frac1{100}$. So $\kappa_i$ is spanned. In Case 2 note that $\frac12\rep{\kappa_i(e)}{2\pi}=\pi\rep{\tilde\kappa_i(e)}1$ and $s\cdot\delta^*=2\pi s\cdot w$. So \cref{lem:remote}, with $y/\pi$ for $y$, shows that the sum in (S3) is at least $\pi^2T_0\ge n^{1+\omega}/(2k)$.

(S4) In Case 2 this is \eqref{eq:equilibrium}. In Case 1 $\abs{\sin\kappa_i(e)}\le2\pi n^{-2\omega}$ and $\cos\kappa_i(e)\ge0$ on $E$.

(S5) Only the equality of the moments remains. The function $p-q$ vanishes outside $E$ and has star sums $0$. So $\sum(p-q)c_i=\sum(p-q)\tilde\lambda_i(\cdot)-\sum(p-q)w_i=0$ by \eqref{eq:exchange} and \cref{lem:weights}.
\end{proof}

The set $\cR$ and the columns do not depend on the weights, and everything except \cref{lem:weights} holds for odd $k$ as well. For odd $n$ we shall replace \cref{lem:weights} by \cref{prop:oddweights}.

\section{Consequences of the Pr\'ekopa--Leindler inequality}\label{sec:convexity}

We use the inequality of Pr\'ekopa and Leindler for two functions with equal weights. Leindler~\cite{Leindler} proved the inequality in dimension one, and Pr\'ekopa~\cite[Theorem~3]{Prekopa} for Borel
measurable functions on $\R^N$, in both cases for any finite number of functions. The case stated here is also proved in the formal development (\cref{sec:formal}).

\begin{theorem}[Pr\'ekopa, Leindler]\label[theorem]{thm:PL}
Let $f,g,h\colon\R^N\to[0,\infty)$ be Borel measurable with $f(x)g(y)\le h(\frac{x+y}2)^2$ for all $x,y\in\R^N$. Then $\int f\cdot\int g\le(\int h)^2$.
\end{theorem}

Let $0<\sigma\le1$. We call a Borel measurable even function $\varphi\colon\R\to[0,1]$ \emph{$\sigma$-peaked} if $\varphi(0)=1$ and $\varphi(x)\ee^{\sigma x^2/2}$ is log-concave, in the sense that
\begin{equation}\label{eq:peaked}
   \varphi(x)\varphi(y)\le\varphi\Big(\frac{x+y}2\Big)^2\exp\Big(-\sigma\Big(\frac{x-y}2\Big)^2\Big)\qquad(x,y\in\R) .
\end{equation}
The exponent comes from $\frac{x^2+y^2}2=(\frac{x+y}2)^2+(\frac{x-y}2)^2$. With $y=-x$ we get
\begin{equation}\label{eq:gaussbound}
   \varphi(x)\le\ee^{-\sigma x^2/2} .
\end{equation}
A $\sigma$-peaked function is $\sigma'$-peaked for $0<\sigma'\le\sigma$. In this section $I$ is a finite set, $\varphi_e$ is $\sigma$-peaked for each $e\in I$, $\mu_e\ge0$ are integers, $\ell_e$ are linear forms on $\R^N$, and $\mathsf K\subset\R^N$ is a bounded convex Borel set with $\mathsf K=-\mathsf K$. Put $\mathsf q(y)=\sum_e\mu_e\ell_e(y)^2$.

\begin{lemma}[Shifts]\label[lemma]{lem:gain}
Let $\beta\in\R^I$, and let $D\ge0$ be such that $\sum_e\mu_e(\beta_e+\ell_e(y))^2\ge D$ for all $y\in\R^N$. Then
\[
   \int_{\mathsf K}\prod_e\varphi_e(\beta_e+\ell_e(y))^{\mu_e}\,dy\le\ee^{-\sigma D/2}\int_{\mathsf K}\prod_e\varphi_e(\ell_e(y))^{\mu_e}\,dy .
\]
\end{lemma}
\begin{proof}
Let $f(y)=\bOne_{\mathsf K}(y)\prod\varphi_e(\beta_e+\ell_e(y))^{\mu_e}$, $g(y)=f(-y)$, and let $h$ be the function $f$ for $\beta=0$. Since $\varphi_e$ is even, $g(y)=\bOne_{\mathsf K}(y)\prod\varphi_e(-\beta_e+\ell_e(y))^{\mu_e}$. Apply \eqref{eq:peaked} to the arguments $\beta_e+\ell_e(x)$ and $-\beta_e+\ell_e(y)$. Half their sum is $\ell_e(\frac{x+y}2)$, and half their difference is
$\beta_e+\ell_e(\frac{x-y}2)$. So
\[
   f(x)g(y)\le h\Big(\frac{x+y}2\Big)^2\exp\Big(-\sigma\sum_e\mu_e\Big(\beta_e+\ell_e\Big(\frac{x-y}2\Big)\Big)^2\Big)\le\ee^{-\sigma D}h\Big(\frac{x+y}2\Big)^2 .
\]
\Cref{thm:PL} gives $(\int f)^2=\int f\int g\le\ee^{-\sigma D}(\int h)^2$.
\end{proof}

\begin{lemma}[Second moments]\label[lemma]{lem:variance}
Suppose $\mathsf Z=\int_{\mathsf K}\prod_e\varphi_e(\ell_e(y))^{\mu_e}dy>0$, and let $\mathsf E$ be the expectation for the probability on $\mathsf K$ with density $\mathsf Z^{-1}\prod_e\varphi_e(\ell_e(y))^{\mu_e}$. Let $a>0$, and let $h$ be a linear form on $\R^N$ with $a\,h(y)^2\le\mathsf q(y)$ for all $y$. Then $\mathsf E\,h^2\le\frac1{\sigma a}$.
\end{lemma}
\begin{proof}
Let $t\in\R$, let $H(y)=\bOne_{\mathsf K}(y)\prod\varphi_e(\ell_e(y))^{\mu_e}$, $f(y)=H(y)\ee^{th(y)}$ and $g(y)=f(-y)$. With $u=\frac{x-y}2$ we obtain from \eqref{eq:peaked}
\[
    f(x)g(y)\le H\Big(\frac{x+y}2\Big)^2\exp\big(-\sigma\mathsf q(u)+2th(u)\big)\le H\Big(\frac{x+y}2\Big)^2\ee^{t^2/(\sigma a)},
\]
since $-\sigma ah^2+2th\le t^2/(\sigma a)$. By \cref{thm:PL} $\mathsf E\,\ee^{th}\le\ee^{t^2/(2\sigma a)}$. The same holds for $-t$. As $\cosh x\ge1+\frac{x^2}2$, we get $\mathsf E\,h^2\le\frac2{t^2}(\ee^{t^2/(2\sigma a)}-1)$. Let $t\to0$.
\end{proof}

Finally we need a peaked function that is equal to the cosine near $0$ and bounds its modulus a little beyond $\frac\pi2$.

\begin{lemma}\label[lemma]{lem:majorant}
Let $x_0=\frac1{10}$ and let $M$ be the even function with $M(x)=\cos x$ for $0\le x\le x_0$ and
\[
   M(x)=\cos(x_0)\exp\Big(\frac{x_0^2-x^2}2-(\tan x_0-x_0)(x-x_0)\Big)\qquad(x\ge x_0) .
\]
Then $M$ is $1$-peaked, $\abs{\cos x}\le M(x)$ for $\abs x\le\frac\pi2+\frac1{10}$, and $M(x)\ge\ee^{-3}$ for $\abs x\le2$. Moreover $\cos x\ge\ee^{-x^2}$ for $\abs x\le1$.
\end{lemma}
\begin{proof}
On $[0,\frac\pi2)$ the function $G(x)=\log\cos x+\frac{x^2}2$ has the derivative $x-\tan x$, which vanishes at $0$ and is decreasing. So $G$ is concave there. The function $\log M(x)+\frac{x^2}2$ is $G$ on $[0,x_0]$, continued by its tangent at $x_0$. It is even, concave and has its maximum $0$ at $x=0$. So $M$ is $1$-peaked. Since a concave function lies below its tangents, $\cos x\le M(x)$ on $[x_0,\frac\pi2)$. We have
$\tan x_0-x_0<0.0004$. So
\[
   M(1.68)\ge0.995\,\ee^{-1.41-0.001}>0.2,\qquad M(2)\ge0.995\,\ee^{-1.995-0.001}>\ee^{-3} .
\]
As $M$ decreases on $[0,\infty)$ and $\abs{\cos x}\le\frac1{10}$ for $\frac\pi2\le x\le\frac\pi2+\frac1{10}$, the first two bounds follow. Finally $\cos x\ge1-\frac{x^2}2$ and $\ee^{-x^2}\le1-x^2+\frac{x^4}2$.
\end{proof}

\begin{remark}
No peaked function can bound $\abs{\cos x}$ for all $x$, by \eqref{eq:gaussbound}. This is why a few letters have to be treated separately in the next section.
\end{remark}

\section{The halving lemma}\label{sec:halving}

In this section we prove \cref{thm:halving}. Let $b\in(0,1]$, $d\ge0$ and $C\ge1$ be given, and put
\begin{equation}\label{eq:halvingconstants}
\begin{gathered}
   r=\frac1{40},\qquad I=\Big\lceil\frac{2000}b\Big\rceil,\qquad r_i=r\,(10C)^{-i}\quad(0\le i\le I),\qquad r_*=r_I,\\
   c_1=\frac{r_*^2}{30C},\qquad\eta=\frac{r_*^2}{100C},\qquad A=\frac6{r_*^2} .
\end{gathered}
\end{equation}
Note that $A\ge60C$. Let the columns, $\cR$, $\mu$, $R$, $m$ and $u$ be as in the theorem, and let $n$ be large in terms of $b,d,C$. We write $\abs\mu=\sum_e\mu_e$. So $\abs\mu\le Cmn\le C^2n^2$. The function $M$ is that of \cref{lem:majorant}, and
\begin{equation}\label{eq:Z}
   Z=\int_{[-r,r]^V}\prod_{e}M(y(e))^{\mu_e}\,dy .
\end{equation}
All estimates will be relative to $Z$, whose value does not matter.

\subsection{The integral}
For $s\in[-\frac12,\frac12]^d$ and $\theta\in[-\pi,\pi]^V$ put $\vartheta=\theta+\sum_is_i\lambda_i\in\R^V$ and
\begin{equation}\label{eq:psi}
   \psi_e=\theta(e)+2\pi\sum_is_ic_i(e)=\vartheta(e)-s\cdot\delta(e)\qquad(e\in E) .
\end{equation}
For $\varepsilon$ as in \cref{sec:coins} let $G(\varepsilon)=\prod_eG_e(\varepsilon_{e,1},\dots,\varepsilon_{e,\mu_e})$ with arbitrary functions $G_e$, and let
\[
   g_e(\psi)=2^{-\mu_e}\sum_{\varepsilon_{e,1},\dots,\varepsilon_{e,\mu_e}}G_e(\varepsilon_e)\,\ee^{\ii\psi T_e} .
\]
Since $\sum_e\psi_eT_e=\sum_v\theta_v\sum_{e\ni v}T_e+2\pi\sum_is_i\sum_ec_i(e)T_e$ has integral coefficients at $\theta_v$ and $2\pi s_i$,
\begin{equation}\label{eq:fourier}
   \int_{[-\frac12,\frac12]^d}\int_{[-\pi,\pi]^V}\prod_eg_e(\psi_e)\,d\theta\,ds=(2\pi)^{3n}2^{-\abs\mu}\sum_{\varepsilon\text{ exact}}G(\varepsilon) .
\end{equation}
For $G=1$ we have $g_e(\psi)=\cos(\psi)^{\mu_e}$. We shall use two other choices of $G$, which correspond to \eqref{eq:coins} and \eqref{eq:paritybound}. Let $C_0=4\ee^6$.

\begin{lemma}\label[lemma]{lem:cells}
Let $G_e=\exp(x_eT_e)$, or let $\mu_e\le2$ and $G_e=\exp(x_e(T_e^2-\mu_e))$, with $\abs{x_e}\le\frac1{2C_0}$. Put $\alpha_e=0$ in the first case, and also in the second case if $\mu_e\ne2$. Put $\alpha_e=C_0\abs{x_e}\le\frac12$ in the second case if $\mu_e=2$. Then for all real $\psi$
\begin{equation}\label{eq:cellone}
    \abs{g_e(\psi)}\le\exp\big(C_0\mu_ex_e^2-\tfrac14\mu_e\sin^2\psi\big),
\end{equation}
and if $\psi-f\in\pi\Z$ with $\abs f\le\frac\pi2+\frac1{10}$, then
\begin{equation}\label{eq:celltwo}
   \abs{g_e(\psi)}\le\exp(C_0\mu_ex_e^2)\,\varphi_e(f)^{\mu_e},\qquad\varphi_e(f):=M(f)\,\ee^{\alpha_ef^2/2} .
\end{equation}
\end{lemma}
\begin{proof}
Write $x=x_e$. In the first case $g_e(\psi)=\cosh(x+\ii\psi)^{\mu_e}$ and $\abs{\cosh(x+\ii\psi)}^2=\cos^2\psi+\sinh^2x$, where $\sinh^2x\le2x^2$. This is at most $\exp(2x^2-\sin^2\psi)$, which gives \eqref{eq:cellone}. Since $\abs{\cos f}\le M(f)$ and $M(f)\ge\ee^{-3}$, it is also at most $M(f)^2(1+2\ee^6x^2)$, which gives \eqref{eq:celltwo}.

In the second case $g_e(\psi)=1$ or $\cos\psi$ if $\mu_e=0$ or $1$, and there is nothing new. Let $\mu_e=2$. The number $T_e^2-2$ is $2$ for two of the four choices of signs, where $T_e=\pm2$, and $-2$ for the others, where $T_e=0$. So
\[
   g_e(\psi)=\tfrac12\big(\ee^{2x}\cos2\psi+\ee^{-2x}\big)=\cosh2x-\ee^{2x}\sin^2\psi .
\]
Let $S=\sin^2\psi$. As $\abs x\le\frac18$, we have $\ee^{2x}\ge\frac34$ and $\cosh2x\le1+4x^2$. So $g_e\le1+4x^2-\frac34S\le\exp(4x^2-\frac12S)$. On the other side $-g_e\le\ee^{2\abs x}-1\le\frac12\le\ee^{-S/2}$. This is \eqref{eq:cellone}. For \eqref{eq:celltwo} write
$g_e=\cos^2f+(\cosh2x-1)-(\ee^{2x}-1)\sin^2f$. With $\abs{\ee^{2x}-1}\le4\abs x$ and $M(f)^{-2}\le\ee^6$ we get $\abs{g_e}\le M(f)^2+4x^2+4\abs xf^2\le M(f)^2\exp(4\ee^6x^2+4\ee^6\abs xf^2)$.
\end{proof}

The functions $\varphi_e$ are $(1-\alpha_e)$-peaked, and hence $\frac12$-peaked. In particular $\varphi_e\le1$.

\subsection{Large energy or a small displacement}
Let $\cG$ be the set of all $\gamma\in\R^V$ that are constant on each type, where the constants $\gamma_2,\gamma_3$ of the types $2$ and $3$ are in $\{2\pi j/n^2:0\le j<n^2\}$ and that of type $1$ is $-\gamma_2-\gamma_3$. So $\card\cG=n^4$, and the elements of $\cG$ are real gauges.

\begin{lemma}\label[lemma]{lem:alternative}
Let $s\in[-\frac12,\frac12]^d$, $\vartheta\in\R^V$ and $\psi_e=\vartheta(e)-s\cdot\delta(e)$. Then at least one of the following holds.
\begin{enumerate}
\item[\textup{(H)}] $\sum_e\mu_e\sin^2\psi_e\ge An\ell$.
\item[\textup{(P)}] There are $\kappa\in\cR$, $\gamma\in\cG$ and $B\subseteq V$ with $2\card B\le An^{1-b/300}$ such that the numbers $y_v=\rep{\vartheta_v-\frac12\kappa_v-\frac12\gamma_v}\pi$ satisfy $\abs{y_v}\le r$ for $v\notin B$, and
\begin{equation}\label{eq:badcost}
    \sum_{e\cap B\ne\emptyset}\mu_e\sin^2\psi_e\ge c_1m\card B .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
If $\sum_E\sin^2\psi_e>n^{2-b/100}$, then (G2) and $R\le\mu$ give (H). Otherwise (S2) provides $\kappa\in\cR$ and $\gamma^0,y^0,z$ with $2\vartheta=\kappa+\gamma^0+2y^0+2\pi z$. Changing the constants of $\gamma^0$ by multiples of $2\pi$ and $z$ accordingly, we may assume that the constants of the types $2$ and $3$ are in $[0,2\pi)$ and that the sum of the three constants is $0$. Then round
the constants of the types $2$ and $3$ down to the grid and change that of type $1$ so that the sum remains $0$. Let $\gamma\in\cG$ be the result. The change is put into $y^0$, which becomes $y^1$ with $\abs{y^1_v-y^0_v}\le2\pi/n^2$. So
\begin{equation}\label{eq:decomposition}
    \vartheta=\tfrac12\kappa+\tfrac12\gamma+y^1+\pi z,\qquad\sum_v(y^1_v)^2\le3n^{1-b/300} .
\end{equation}
Here $y_v=\rep{y^1_v}\pi$ and $\abs{y_v}\le\abs{y^1_v}$. Let $\cT_i=\{v:\abs{y_v}>r_i\}$. Then $\cT_0\subseteq\cT_1\subseteq\cdots$ and $\card{\cT_i}\le3n^{1-b/300}/r_i^2\le\frac12An^{1-b/300}$ for $i\le I$. If $\cT_0=\emptyset$, then (P) holds with $B=\emptyset$. Otherwise there is $i<I$ with $\card{\cT_{i+1}}\le n^{b/1000}\card{\cT_i}$, since $n^{Ib/1000}\ge n^2>3n$. Put
$B=\cT_i$.

Let $v\in B$, and let $e\ni v$ be a cell of $E$ whose other two letters are not in $\cT_{i+1}$. Since $\gamma(e)=0$, the number $\psi_e$ is congruent modulo $\pi$ to $\frac12\kappa(e)+y_v+h$ with $\abs h\le2r_{i+1}+\frac d2n^{-b/100}\le3r_{i+1}$. We use $\sin^2(x+h)\ge\frac12\sin^2x-h^2$. With $R\le\mu$, (G1) and (G5) we get
\[
   \sum_{e\ni v}\mu_e\sin^2\psi_e\ge\frac12\Big(\frac mC\sin^2y_v-\eta m\Big)-\frac12\sum_w\mu_{e(v,w)}-9Cm\,r_{i+1}^2 ,
\]
where $w$ runs over the letters of $\cT_{i+1}$ whose type is not that of $v$. Now sum over $v\in B$. By (G3) with $S=B$ and $S'=\cT_{i+1}$ the sum of the $\mu_{e(v,w)}$ is at most $\eta m\card B$. Moreover $\abs{y_v}\le\frac\pi2$ gives $\sin^2y_v\ge0.4\,y_v^2\ge0.4\,r_i^2$. Hence
\[
   \sum_{v\in B}\sum_{e\ni v}\mu_e\sin^2\psi_e\ge m\card B\Big(\frac{0.2\,r_i^2}C-\eta-\frac{9r_i^2}{100C}\Big)\ge\frac{r_*^2}{10C}\,m\card B .
\]
Each cell is counted at most three times. This gives \eqref{eq:badcost}.
\end{proof}

In case (P) put
\begin{equation}\label{eq:f}
   \beta_e=\tfrac12\rep{\kappa(e)}{2\pi}-s\cdot\delta(e),\qquad f_e=\beta_e+y(e)\qquad(e\in E) .
\end{equation}
Then $\psi_e-f_e\in\pi\Z$, since $\gamma(e)=0$ and $\frac12\kappa(e)-\frac12\rep{\kappa(e)}{2\pi}\in\pi\Z$. If $e\cap B=\emptyset$ then $\abs{f_e}\le\frac\pi2+\frac d2n^{-b/100}+3r\le\frac\pi2+\frac1{10}$.

We also note how the measure changes. For fixed $a\in\R^V$ the image of the Lebesgue measure on $[-\pi,\pi]^V$ under $\theta\mapsto(\rep{\theta_v-a_v}\pi)_{v\in V}$ is $2^{3n}$ times the Lebesgue measure on $(-\frac\pi2,\frac\pi2]^V$. The same factor $2^{3n}$ will occur in the upper and in the lower bounds.

\subsection{Putting letters back}
Let $B$ be a non-empty set of letters with $2\card B\le An^{1-b/300}$. We first enlarge $B$ a little.

\begin{lemma}\label[lemma]{lem:closure}
There is $\bar B\supseteq B$, depending only on $B$, with $\card{\bar B}\le2\card B$, such that every letter $w\notin\bar B$ satisfies $\sum_{e\ni w,\,e\cap\bar B\ne\emptyset}\mu_e<\frac m{4C}$.
\end{lemma}
\begin{proof}
Add to $B$, one after the other, letters that violate the inequality for the current set. Suppose that $\card B$ letters are added, and let $S$ be the set obtained, $\card S=2\card B$. For each added letter $w$ the sum of $\mu_{e(v,w)}$ over the earlier letters $v$ of types different from that of $w$ is at least $\frac m{4C}$. So the sum over all ordered pairs in $S\times S$ of letters of different types is at least
$2\card B\frac m{4C}=\frac m{4C}\card S$. By (G3) with $S'=S$ it is at most $\eta m\card S$. This is impossible since $\eta<\frac1{4C}$. So the procedure stops earlier.
\end{proof}

Let $V'=V\setminus\bar B$. It contains letters of all three types, since $\card{\bar B}<n$ for large $n$.

\begin{lemma}\label[lemma]{lem:gapoff}
For every $y\in\R^{V'}$ there is a real gauge $\gamma$ with
\[
   \frac m{2C}\sum_{v\in V'}(y_v-\gamma_v)^2\le\mathsf q(y):=\sum_{e\subseteq V'}\mu_e\,y(e)^2 .
\]
This also holds for $B=\bar B=\emptyset$.
\end{lemma}
\begin{proof}
Let $\gamma$ be a real gauge for which $G=\sum_{v\in V'}(y_v-\gamma_v)^2$ is minimal. Extend $y$ to $V$ by $y_v=\gamma_v$ for $v\in\bar B$. Apply (G4) to this vector. For the gauge $\gamma'$ obtained there, $mG\le m\sum_{v\in V'}(y_v-\gamma_v')^2\le C\sum_eR_ey(e)^2$. If a cell $e$ meets $\bar B$, then $y(e)=\sum_{v\in e\cap V'}(y_v-\gamma_v)$ has at most two terms, and
$y(e)^2\le2\sum_{v\in e\cap V'}(y_v-\gamma_v)^2$. By \cref{lem:closure} these cells contribute at most $2\cdot\frac m{4C}G$ to $\sum_eR_ey(e)^2$. So $mG\le C\mathsf q(y)+\frac12mG$.
\end{proof}

Let
\[
   Z_{V'}=\int_{[-r,r]^{V'}}\prod_{e\subseteq V'}M(y(e))^{\mu_e}\,dy,\qquad Z^\varphi_{V'}=\int_{[-r,r]^{V'}}\prod_{e\subseteq V'}\varphi_e(y(e))^{\mu_e}\,dy .
\]

\begin{lemma}\label[lemma]{lem:restore}
We have $Z_{V'}\le\big(\tfrac12\sqrt m\,\ee^{72C^2}\big)^{\card{\bar B}}Z$.
\end{lemma}
\begin{proof}
Let $\mathsf E$ be the expectation for the probability on $[-r,r]^{V'}$ with density proportional to $\prod_{e\subseteq V'}M(y(e))^{\mu_e}$. For each type $i$ fix a letter $o_i\in V'$ of this type. Let $v\in V'$ have type $i$, and let $\gamma$ be as in \cref{lem:gapoff}. Then
\[
  (y_v-y_{o_i})^2\le2(y_v-\gamma_v)^2+2(y_{o_i}-\gamma_{o_i})^2\le\frac{4C}m\mathsf q(y),\qquad\Big(\sum_iy_{o_i}\Big)^2=\Big(\sum_i(y_{o_i}-\gamma_{o_i})\Big)^2\le\frac{6C}m\mathsf q(y) .
\]
So \cref{lem:variance} with $\sigma=1$ gives
\begin{equation}\label{eq:moments}
  \mathsf E(y_v-y_{o_i})^2\le\frac{4C}m,\qquad\mathsf E\Big(\sum_iy_{o_i}\Big)^2\le\frac{6C}m .
\end{equation}

Let $\varsigma=\frac1{r\sqrt m}<1$. In the integral \eqref{eq:Z} we restrict the variables. For $v\in\bar B$ of type $i$ put $y_v=(1-\varsigma)y_{o_i}+\varsigma x_v$ with $x_v\in[-r,r]$. Then $y_v\in[-r,r]$, and for fixed $y|_{V'}$ the map $x\mapsto y|_{\bar B}$ is injective with Jacobian $\varsigma^{\card{\bar B}}$. So
\[
   Z\ge\varsigma^{\card{\bar B}}\int_{[-r,r]^{\bar B}}\int_{[-r,r]^{V'}}\prod_{e\subseteq V'}M(y(e))^{\mu_e}\prod_{e\cap\bar B\ne\emptyset}M(y(e))^{\mu_e}\,dy\,dx .
\]
All $\abs{y(e)}$ are at most $3r<\frac1{10}$, so $M(y(e))=\cos y(e)\ge\exp(-y(e)^2)$. By Jensen's inequality the inner integral is at least $Z_{V'}\exp(-\sum_{e\cap\bar B\ne\emptyset}\mu_e\mathsf E\,y(e)^2)$. For such a cell $e=\{v_1,v_2,v_3\}$, with $v_i$ of type $i$, write $y(e)=\sum_i(y_{v_i}-y_{o_i})+\sum_iy_{o_i}$. If $v_i\in\bar B$ then
$\abs{y_{v_i}-y_{o_i}}\le2r\varsigma=\frac2{\sqrt m}$. With \eqref{eq:moments} and the Cauchy--Schwarz inequality for four terms, $\mathsf E\,y(e)^2\le4\big(3\cdot\frac{4C}m+\frac{6C}m\big)=\frac{72C}m$. By (G1) the sum of $\mu_e$ over the cells that meet $\bar B$ is at most $Cm\card{\bar B}$. Therefore
\[
  Z\ge(2r\varsigma)^{\card{\bar B}}\,\ee^{-72C^2\card{\bar B}}Z_{V'} ,
\]
and $2r\varsigma=\frac2{\sqrt m}$.
\end{proof}

\begin{lemma}\label[lemma]{lem:relax}
We have $Z^\varphi_{V'}\le\exp\big(\frac{6C}m\sum_e\mu_e\alpha_e\big)Z_{V'}$, also for $V'=V$.
\end{lemma}
\begin{proof}
Let $\mathsf E^\varphi$ be the expectation for the density proportional to $\prod_{e\subseteq V'}\varphi_e(y(e))^{\mu_e}$. By Jensen's inequality
\[
 \frac{Z_{V'}}{Z^\varphi_{V'}}=\mathsf E^\varphi\exp\Big(-\frac12\sum_{e\subseteq V'}\mu_e\alpha_ey(e)^2\Big)\ge\exp\Big(-\frac12\sum_{e\subseteq V'}\mu_e\alpha_e\mathsf E^\varphi y(e)^2\Big) .
\]
With the gauge of \cref{lem:gapoff}, $y(e)^2=\big(\sum_{v\in e}(y_v-\gamma_v)\big)^2\le\frac{6C}m\mathsf q(y)$. So $\mathsf E^\varphi y(e)^2\le\frac{12C}m$ by \cref{lem:variance} with $\sigma=\frac12$.
\end{proof}

\subsection{Upper bounds}\label{sec:upper}
We first compare with the region (H).

\begin{lemma}\label[lemma]{lem:lowerZ}
For large $n$, $(2\pi)^{3n}\ee^{-An\ell/4}\le\ee^{-n\ell}\,2^{3n}Z$.
\end{lemma}
\begin{proof}
On the box $\abs{y_v}\le\frac1{\sqrt m}\le r$ we have $M(y(e))=\cos y(e)\ge\ee^{-9/m}$ for all cells. So $Z\ge(\frac2{\sqrt m})^{3n}\ee^{-9\abs\mu/m}\ge m^{-3n/2}\ee^{-9Cn}$, where $m\le Cn$ and thus $\log m\le C\ell$. So $\log Z\ge-(\frac32C+9C)n\ell$. Since $3n\log\pi\le3.5\,n\ell$ and $\frac A4\ge15C$, the claim follows.
\end{proof}

Let $w_\Sigma=C_0\sum_e\mu_ex_e^2+\frac{6C}m\sum_e\mu_e\alpha_e$. Consider one term of (P), with fixed $s,\kappa,\gamma,B$. We integrate $\prod_e\abs{g_e(\psi_e)}$ over the set of $\theta$ for which (P) holds with these data. Use \eqref{eq:cellone} and \eqref{eq:badcost} for the cells that meet $B$, and \eqref{eq:celltwo} with $f_e$ from \eqref{eq:f} for the other cells. Pass from $\theta$ to
$y$. We get at most
\[
   2^{3n}\exp\Big(C_0\sum_e\mu_ex_e^2-\frac{c_1}4m\card B\Big)\int\prod_{e\cap B=\emptyset}\varphi_e(\beta_e+y(e))^{\mu_e}\,dy ,
\]
where $\abs{y_v}\le\frac\pi2$ for $v\in B$ and $\abs{y_v}\le r$ for $v\notin B$.

Let $B\ne\emptyset$. We omit the factors for the cells that meet $\bar B$, which are at most $1$, and let $y_v$ range over $[-\frac\pi2,\frac\pi2]$ for all $v\in\bar B$. By \cref{lem:gain} with $D=0$ and \cref{lem:relax,lem:restore} the integral is at most
\[
   \pi^{\card{\bar B}}Z^\varphi_{V'}\le\exp\Big(\frac{6C}m\sum_e\mu_e\alpha_e\Big)\Big(\frac\pi2\sqrt m\,\ee^{72C^2}\Big)^{2\card B}Z .
\]
Let $\rho=\big(\frac\pi2\sqrt m\,\ee^{72C^2}\big)^2\ee^{-c_1m/4}$. Since $m\ge n^b$, we have $\rho\le\ee^{-n^{b/2}}$ for large $n$. The sum over all $B\ne\emptyset$ of $\rho^{\card B}$ is at most $(1+\rho)^{3n}-1\le6n\rho$.

Let $B=\emptyset$. By \cref{lem:gain} with $D=0$ and \cref{lem:relax} the integral is at most $\exp(\frac{6C}m\sum\mu_e\alpha_e)Z$. If $\alpha=0$ and $\kappa$ is not spanned, then (G6) and $R\le\mu$ allow $D=n^{b/200}$ and $\sigma=1$, and we get the better bound $\ee^{-n^{b/200}/2}Z$.

In the region (H) the product is at most $\exp(C_0\sum\mu_ex_e^2-\frac14An\ell)$ by \eqref{eq:cellone}, and we use \cref{lem:lowerZ}. Sum over the at most $n^{C+4}$ pairs $(\kappa,\gamma)$. This proves the following lemma.

\begin{lemma}\label[lemma]{lem:upper}
Let $G$ be as in \cref{lem:cells}. For large $n$ and every $s\in[-\frac12,\frac12]^d$
\[
   \int_{[-\pi,\pi]^V}\prod_e\abs{g_e(\psi_e)}\,d\theta\le n^{C+5}\,\ee^{w_\Sigma}\,2^{3n}Z .
\]
If $G=1$, then the part of this integral over those $\theta$ for which \textup{(H)} holds, or \textup{(P)} holds with $B\ne\emptyset$ or with $\kappa$ not spanned, is at most
\begin{equation}\label{eq:negative}
   \Big(\ee^{-n\ell}+n^{C+4}\big(6n\rho+\ee^{-n^{b/200}/2}\big)\Big)2^{3n}Z .
\end{equation}
\end{lemma}

\subsection{Positivity}
Now let $G=1$, and let $F(s,\theta)=\prod_e\cos(\psi_e)^{\mu_e}$. This is a real function.

\begin{lemma}\label[lemma]{lem:positive}
If \textup{(P)} holds at $(s,\theta)$ with $B=\emptyset$ and a spanned $\kappa$, then $F(s,\theta)>0$.
\end{lemma}
\begin{proof}
Let $t$ be as in (S3) and $\kappa(e)=t\cdot\delta(e)+2\pi a_e$ with $a_e\in\Z$. Write $\vartheta_v=\frac12\kappa_v+\frac12\gamma_v+y_v+\pi z_v$ with $z_v\in\Z$. Then
\[
   \psi_e=f_e+\pi(a_e+z(e)),\qquad f_e=\tfrac12t\cdot\delta(e)-s\cdot\delta(e)+y(e) ,
\]
and $\abs{f_e}\le\frac1{200}+\frac1{40}+3r<\frac\pi2$ for large $n$. So $\cos f_e>0$, and the sign of $F$ is $(-1)^N$ with $N=\sum_e\mu_e(a_e+z(e))$. Since $\mu\equiv u$ modulo $2$, $N$ has the parity of $\sum_eu_e(a_e+z(e))$, which is $0$ by \cref{lem:signs}.
\end{proof}

The lemma holds for all $s$ and all $y$ in the box. No relation between $s$ and $t$ is needed.

\begin{lemma}\label[lemma]{lem:main}
Let $\sigma_0=(Cn)^{-2}$. For large $n$
\[
   \int_{[-\frac12,\frac12]^d}\int_{[-\pi,\pi]^V}F\,d\theta\,ds\ge\frac{(2\sigma_0)^d}{2\ee}\,2^{3n}Z .
\]
\end{lemma}
\begin{proof}
Let $\cP$ be the set of all $(s,\theta)$ with $\abs{s_i}\le\sigma_0$ for all $i$ and $\abs{y_v}\le r$ for all $v$, where $y_v=\rep{\vartheta_v}\pi$. There $\psi_e=y(e)-s\cdot\delta(e)+\pi z(e)$ with $z\in\Z^V$. As in the last proof, with $a=0$, the signs cancel, and $F=\prod_e\cos(y(e)-s\cdot\delta(e))^{\mu_e}$. We have $\abs{s\cdot\delta(e)}\le\sigma_0$ for large $n$. The
derivative of $\log\cos$ is at most $1$ in modulus on $[-\frac12,\frac12]$. So
\[
   F\ge\exp(-\abs\mu\sigma_0)\prod_e\cos(y(e))^{\mu_e}\ge\ee^{-1}\prod_eM(y(e))^{\mu_e}\quad\text{on }\cP .
\]
The integral of $F$ over $\cP$ is at least $(2\sigma_0)^d\ee^{-1}2^{3n}Z$. Outside $\cP$ we use $F\ge-\abs F\bOne_{\{F<0\}}$. By \cref{lem:alternative,lem:positive} a point with $F<0$ satisfies (H), or (P) with $B\ne\emptyset$ or with a representative that is not spanned. So \eqref{eq:negative} bounds the negative part. Since $(2\sigma_0)^d$ is a fixed power of $n$, and the terms in \eqref{eq:negative} are
smaller than every power of $n$, the negative part is at most half of the main part.
\end{proof}

\begin{proof}[Proof of \cref{thm:halving}]
\Cref{lem:main} and \eqref{eq:fourier} with $G=1$ show that there are exact families. Dividing \eqref{eq:fourier} for $G$ by \eqref{eq:fourier} for $1$, we get from \cref{lem:upper,lem:main}
\[
   \E_*G\le2\ee\,(2\sigma_0)^{-d}n^{C+5}\ee^{w_\Sigma}\le\exp(Q\ell+w_\Sigma),
\]
with a constant $Q$ that depends on $C$ and $d$. The unknown quantity $2^{3n}Z$ has cancelled. In the first case of \cref{lem:cells} $w_\Sigma=C_0\sum\mu_ex_e^2$. In the second case $\alpha_e\le C_0\abs{x_e}$, so $w_\Sigma\le C_0\sum\mu_ex_e^2+\frac{6CC_0}m\sum\mu_e\abs{x_e}$. So \eqref{eq:coins} and \eqref{eq:paritybound} hold with $C_1=6CC_0$.
\end{proof}

\begin{remark}
The proof uses only the pair property and the conditions in \cref{thm:halving}, but no other property of Latin squares. The function $u$ is the only arithmetic input. If there is no such $u$, the peaks can have both signs. For instance, let $n$ be even and large, let $k$ be odd and let $w$ be the indicator function of a $2k$-plex in the
addition table of $\Z_n$. Then there are no exact signs for $\mu=w$ with $d=0$, since they would give a $k$-plex.
\end{remark}

\section{The descent}\label{sec:descent}

In this section we prove \cref{prop:descent}. Fix $b\in(0,\frac12]$, $C\ge1$ and $d_0$. Put $C_{\mathrm H}=\max(C,128)$ and let $A,\eta,Q,C_1$ be the constants of \cref{thm:halving} for $C_{\mathrm H}$ and all $d\le d_0$, as explained in \cref{sec:constants}. Let a selection with parameters $(b,C,k)$ and $d\le d_0$ columns be given, $n^b\le k\le n/256$, and let $n$ be
large in terms of these constants. We write $E=E_X$.

\subsection{States}
Let $j\ge0$. A \emph{state} of level $j$ is a function $w\colon\Om\to\Z_{\ge0}$ with $w-2^jq\in\cK$. Then $w$ vanishes outside $E$ and has all star sums equal to $2^jk$.

\begin{lemma}\label[lemma]{lem:step}
Let $w$ be a state of level $j\ge1$, let $0\le\mu\le w$ and $\mu\equiv w\pmod2$. Then $u=w-2^jq$ is in $\cK$ and $u\equiv\mu\pmod2$. If $\varepsilon$ is an exact family of signs for $\mu$, then $w'=\frac12(w+T)$ is a state of level $j-1$.
\end{lemma}
\begin{proof}
The first statement is clear as $j\ge1$. Since $T\equiv\mu\equiv w$ and $\abs T\le\mu\le w$, $w'$ is integral and nonnegative. Finally $2(w'-2^{j-1}q)=(w-2^jq)+T$ has vanishing star sums and moments.
\end{proof}

A state $w$ of level $0$ with $w\le1$ is the indicator function of a $k$-plex.

\begin{lemma}\label[lemma]{lem:start}
Let $\epsilon'>0$. For all sufficiently large $J$ there is a state $w$ of level $J$ with $\abs{w_e-2^Jp_e}\le\epsilon'2^J$ for all $e$.
\end{lemma}
\begin{proof}
By (S5) $p-q$ belongs to the space $\cK_\R$ of all real functions on $\Om$ that vanish outside $E$ and have vanishing star sums and moments. This space is defined by linear equations with integral coefficients, so it has a basis $b_1,\dots,b_N$ in $\cK$. Let $p-q=\sum_it_ib_i$ with $t_i\in\R$, and let $[x]$ be an integer nearest to $x$. Put $w=2^Jq+\sum_i[2^Jt_i]b_i$. Then $w-2^Jq\in\cK$ and
$\abs{w-2^Jp}\le\frac12\sum_i\abs{b_i}$. This is at most $\epsilon'2^J$ for large $J$. We may assume that $\epsilon'<\frac{2k}{5n}$. Then $w\ge0$, since $p\ge\frac{2k}{5n}$ on $E$.
\end{proof}

Here $J$ depends on the square. Let $j_0$ be the integer with
\begin{equation}\label{eq:jzero}
   8n<2^{j_0}k\le16n .
\end{equation}
Since $k\le n/256$ we have $j_0\ge12$, and $2^{j_0}\le16n$ gives $j_0\le4\ell$. Apply \cref{lem:start} with $\epsilon'=\frac k{10n}$ and some $J>j_0$, and put $\hat p=2^{-J}w$. Then
\begin{equation}\label{eq:phat}
   0.3\,\frac kn\le\hat p_e\le1.7\,\frac kn\qquad(e\in E) .
\end{equation}

\subsection{Dense levels}
We first go from level $J$ to level $j_0$. At level $j>j_0$ let $\mu_e=1$ if $e\in E$ and $w_e$ is odd, $\mu_e=2$ if $e\in E$ and $w_e$ is even, and $\mu_e=0$ outside $E$. We claim that the states can be chosen so that
\begin{equation}\label{eq:denseinvariant}
    \abs{w_e-2^j\hat p_e}\le2\qquad(e\in E) .
\end{equation}
For $j=J$ the left side is $0$. If \eqref{eq:denseinvariant} holds at some level $j\ge j_0$, then $w_e\ge2^j\cdot0.3\frac kn-2\ge0.3\cdot8-2>0$ on $E$, and so $\mu\le w$. If $w'=\frac12(w+T)$ with $\abs T\le2$, then $\abs{w'_e-2^{j-1}\hat p_e}\le\frac12\cdot2+\frac12\cdot2$. So \eqref{eq:denseinvariant} is preserved. It remains to see that exact signs exist.

\begin{lemma}\label[lemma]{lem:densegood}
For large $n$ the pair $(\mu,\bOne_E)$ is good of order $n$ with constants $(b,C_{\mathrm H},A,\eta)$, for every $\mu$ with $\bOne_E\le\mu\le2\cdot\bOne_E$.
\end{lemma}
\begin{proof}
Every letter is in at least $n-\card X$ cells of $E$. This gives (G1). (G2) holds as $n^{2-b/100}\ge An\ell$. In (G3) the sum is at most $2\card S\card{S'}\le2An^{1-b/300}\card S\le\eta n\card S$.

(G4) Let $y\in\R^V$ and let $\gamma$ be the real gauge for which $y'=y-\gamma$ has the same sum $\sigma$ over each type. Then $\sum_{e\in\Om}y'(e)^2=n\sum_v(y'_v)^2+6\sigma^2$. The cells outside $E$ contribute at most $3\sum_{e\notin E}\sum_{v\in e}(y'_v)^2\le3\card X\sum_v(y'_v)^2$. So
\begin{equation}\label{eq:gapE}
   \sum_{e\in E}y(e)^2\ge(n-3\card X)\sum_v(y_v-\gamma_v)^2\ge\frac n2\sum_v(y_v-\gamma_v)^2 .
\end{equation}

(G5) is a special case of the following computation, which we shall need again. Let $R\ge0$, $v\in V$, and let $N$, $c$ and $s$ be the sums of $R_e$, $R_e\cos\kappa(e)$ and $R_e\sin\kappa(e)$ over the cells $e\ni v$. Then $c\le N$ and
\begin{equation}\label{eq:balance}
  \sum_{e\ni v}R_e\sin^2(\tfrac12\kappa(e)+x)=\tfrac12(N-c\cos2x+s\sin2x)\ge\tfrac12N\sin^2x-\tfrac12\max(-c,0)-\tfrac12\abs s .
\end{equation}
For $\cos2x\ge0$ use $N-c\cos2x\ge N(1-\cos2x)=2N\sin^2x$, and for $\cos2x<0$ use $-c\cos2x\ge-\max(-c,0)$. For $R=\bOne_E$ we have $N\ge\frac n2$, and (S4) bounds the other terms by $n^{1-b/300}\le\eta n$.

(G6) follows from (S3), since $n^{1+b/100}/(Ck)\ge n^{b/200}$.
\end{proof}

By \cref{lem:densegood,lem:step,thm:halving} there are exact signs at each level $j>j_0$. So we reach a state of level $j_0$ with \eqref{eq:denseinvariant}. There is no accumulation of errors, and no bound on $J$ is needed.

\subsection{The sets \texorpdfstring{$R_t$}{Rt}}
From now on we count the steps by $t=j_0-j$. For $0\le t\le j_0$ let $w^{(t)}$ be the state of level $j_0-t$. We put
\[
   \rho_t=2^{-t},\qquad m_t=2^{j_0-t}k,\qquad\text{so that}\quad8\rho_tn<m_t\le16\rho_tn .
\]
The star sums of $w^{(t)}$ are equal to $m_t$. For $t<j_0$ we have $m_t\ge2k\ge n^b$ and $m_t\le16n\le C_{\mathrm H}n$. Let $\mu^{(0)}$ be defined as at the dense levels, and let $\mu^{(t)}\in\{0,1\}$ be the parity of $w^{(t)}$ for $1\le t<j_0$. Let $R_0=E$ and
\[
   R_{t+1}=\{e\in R_t:\ w^{(t+1)}_e\text{ is odd}\} .
\]
We identify $R_t$ with its indicator function. Then $R_t\le\mu^{(t)}\le w^{(t)}$.

\begin{lemma}\label[lemma]{lem:values}
We have $w^{(0)}\le29$, $w^{(t)}-1\le14\cdot2^{1-t}$ for $t\ge1$, and $w^{(t)}\le1$ for $t\ge5$.
\end{lemma}
\begin{proof}
By \eqref{eq:denseinvariant}, \eqref{eq:phat} and \eqref{eq:jzero} $w^{(0)}\le16\cdot1.7+2<30$. So $w^{(1)}\le\frac12(w^{(0)}+\mu^{(0)})\le15$. For $t\ge1$ we have $w^{(t+1)}\le\frac12(w^{(t)}+1)$, that is $w^{(t+1)}-1\le\frac12(w^{(t)}-1)$. For $t\ge5$ the bound is less than $1$.
\end{proof}

\begin{table}[ht]
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Level & Step & Values of $w$ on $E$ & $\mu$ & $R$ \\
\midrule
$J,\dots,j_0+1$ & & within $2$ of $2^j\hat p$ & $1$ or $2$, parity of $w$ & $\bOne_E$ \\
$j_0$ & $t=0$ & $\le29$ & $1$ or $2$, parity of $w$ & $R_0=\bOne_E$ \\
$j_0-1,\dots,j_0-4$ & $t=1,2,3,4$ & $\le15,\,8,\,4,\,2$ & $0$ or $1$, parity of $w$ & $R_t$ \\
$j_0-5,\dots,1$ & $t=5,\dots,j_0-1$ & $0$ or $1$ & $w$ & $R_t$ \\
$0$ & $t=j_0$ & $0$ or $1$ & no halving: $w$ is a $k$-plex & \\
\bottomrule
\end{tabular}
\medskip
\caption{The halvings. At level $j$ all star sums of $w$ are $2^jk$.}\label{tab:levels}
\end{table}

\Cref{tab:levels} summarizes the situation. Since $j_0\ge5$, the final state $w^{(j_0)}$ has values in $\{0,1\}$ and is a $k$-plex. So we only have to show that the signs can be chosen, step by step, in such a way that $(\mu^{(t)},R_t)$ is good of order $m_t$ for every $t<j_0$.

\subsection{Statistics after one step}
Let
\[
   \epsilon=n^{-b/1000},\qquad P(\Lambda)=\frac{C_1}\epsilon(Q\ell+\Lambda)\quad(\Lambda\ge0) .
\]
Suppose that step $t$ can be made, that is, $(\mu,R)=(\mu^{(t)},R_t)$ is good of order $m=m_t$. Let $\Prob_*$ be the uniform law on the exact signs for $\mu^{(t)}$. Under this law $w^{(t+1)}$ and $R_{t+1}$ are random, while $w^{(t)}$ and $R_t$ are fixed.

\begin{lemma}\label[lemma]{lem:onestep}
Let $x\colon\Om\to[0,1]$ and $\Lambda\ge0$. Each of the following holds outside an event of $\Prob_*$-probability at most $4\ee^{-\Lambda}$.
\begin{align}
   \sum_ex_ew^{(t+1)}_e&\le\big(\tfrac12+\epsilon\big)\sum_ex_ew^{(t)}_e+P(\Lambda),\label{eq:stepw}\\
   \Big|\sum_{e\in R_{t+1}}x_e-\frac12\sum_{e\in R_t}x_e\Big|&\le2\epsilon\sum_{e\in R_t}x_e+P(\Lambda) .\label{eq:stepR}
\end{align}
\end{lemma}
\begin{proof}
Let $x'\colon\Om\to[-1,1]$ and $0<\lambda\le\frac1{C_1}$. By \eqref{eq:coins} and Markov's inequality
\begin{equation}\label{eq:markov}
   \Big|\sum_ex'_eT_e\Big|\le\frac{Q\ell+\Lambda}\lambda+C_1\lambda\sum_e\mu_e(x'_e)^2
\end{equation}
outside an event of probability $2\ee^{-\Lambda}$. If $\mu\le2$ then, by \eqref{eq:paritybound}, $\sum_ex'_e(T_e^2-\mu_e)$ satisfies the same bound with the additional term $\frac{C_1}m\sum_e\mu_e\abs{x'_e}$. With $\lambda=\epsilon/C_1$ the right side of \eqref{eq:markov} is $P(\Lambda)+\epsilon\sum\mu_e(x_e')^2$.

The first claim follows from $w^{(t+1)}=\frac12(w^{(t)}+T)$ and $\mu\le w^{(t)}$. For the second, let $e\in R_t$. If $\mu_e=1$, then $T_e=\pm1$, and $w^{(t+1)}_e=\frac12(w^{(t)}_e+T_e)$ is odd for exactly one of the two signs. If $\mu_e=2$, which occurs only for $t=0$, then $w^{(1)}_e=\frac12w^{(0)}_e+\frac12T_e$ with $T_e\in\{0,\pm2\}$. Its parity is that of $\frac12w_e^{(0)}$ if $T_e=0$, and the opposite one if $T_e=\pm2$. So there are
signs $a_e$, which depend only on $w^{(t)}$, such that
\begin{equation}\label{eq:parityidentity}
  \bOne_{\{w^{(t+1)}_e\text{ odd}\}}=\begin{cases}\frac12+\frac12a_eT_e&\text{if }\mu_e=1,\\[2pt]\frac12+\frac14a_e(T_e^2-2)&\text{if }\mu_e=2 .\end{cases}
\end{equation}
We multiply by $x_e$, sum over $R_t$ and use the two deviation bounds, for the cells with $\mu_e=1$ and with $\mu_e=2$. The left side of \eqref{eq:stepR} is at most
$\frac12P+\frac\epsilon2\sum_{R_t}x_e+\frac14P+\frac{2\epsilon}4\sum_{R_t}x_e+\frac{2C_1}{4m}\sum_{R_t}x_e$. For $t=0$ we have $m>8n$, so the last term is at most $\epsilon\sum_{R_t}x_e$. For $t>0$ it does not occur.
\end{proof}

Now let $x\colon\Om\to[0,1]$ be fixed for all steps, and suppose that \eqref{eq:stepw} and \eqref{eq:stepR} hold for $x$ with the same $\Lambda$ in all steps before $t$. Let $u_t$ be $\sum_{R_t}x_e$ or $\sum_ex_ew_e^{(t)}$. For large $n$ we have $2\epsilon\le\frac14$. Solving the recursion $u_{t+1}\le(\frac12+2\epsilon)u_t+P$ and the corresponding lower one, we get
\begin{equation}\label{eq:allsteps}
   u_t\le(1+\varpi)\rho_tu_0+4P(\Lambda),\qquad\sum_{R_t}x_e\ge(1-\varpi)\rho_t\sum_{R_0}x_e-4P(\Lambda),\qquad\varpi:=32\,\epsilon\,\ell .
\end{equation}
Here we used $t\le j_0\le4\ell$ and $(1\pm4\epsilon)^t\in[1-\varpi,1+\varpi]$. \emph{The relative error $\varpi$ tends to $0$ as a power of $n$, and it does not grow with $t$.}

\subsection{The tests}\label{sec:tests}
We list the functions to which we apply \cref{lem:onestep} in every step. Put $\Lambda_*=C_3\ell$, where $C_3$ depends only on $C$ and $d_0$ and is large enough. Let $\mathsf S=\{-\frac12+\frac i{n^2}:0\le i\le n^2\}^d$.
\begin{enumerate}
\item[(T1)] $x_e=\bOne_E\sin^2(\theta(e)-s\cdot\delta(e))$ for $s\in\mathsf S$ and $\theta\in\{2\pi i/n^2:0\le i<n^2\}^V$, with $\Lambda_1=10n\ell$.
\item[(T2)] $x_e=\bOne_{\{e\in E,\,e\ni v\}}$ for $v\in V$, and the positive and negative parts of $\cos\kappa(e)$ and $\sin\kappa(e)$, multiplied by this function, for $v\in V$ and $\kappa\in\cR$, with $\Lambda_*$.
\item[(T3)] $x_e=\frac16\bOne_E\,\card{\{(v,w)\in S\times S':v\ne w,\ v,w\in e\}}$ for all non-empty $S,S'\subseteq V$, with $\Lambda_{S,S'}=3\ell(\card S+\card{S'})$.
\item[(T4)] The functions in \cref{sec:outside}, with $\Lambda_*$.
\end{enumerate}
The number of tests in (T1) is at most $n^{6n}(n^2+1)^d$, which is much smaller than $\ee^{\Lambda_1}$. The number of tests in (T2) and (T4) is at most a fixed power of $n$. For (T3) we have $\sum_{S,S'\ne\emptyset}\ee^{-\Lambda_{S,S'}}=\big((1+\ee^{-3\ell})^{3n}-1\big)^2=O(n^{-4})$. So in each step, with positive probability, all the inequalities hold for all tests. We choose such a family of signs, and then we go to the next step. So we need no estimate for all steps simultaneously.

It remains to show that, if all inequalities hold in the steps before $t$, where $t<j_0$, then $(\mu^{(t)},R_t)$ is good of order $m=m_t$ with constants $(b,C_{\mathrm H},A,\eta)$. This is done by induction on $t$. For $t=0$ the pair $(\mu^{(0)},R_0)$ satisfies the conditions by the same estimates, where no test is needed. We often use
\begin{equation}\label{eq:room}
    \rho_tn\ge\tfrac1{16}m_t\ge\tfrac1{16}n^b,\qquad P(\Lambda_*)\le C\ell\,n^{b/1000} .
\end{equation}

\smallskip\emph{Condition} (G1). Since $\mu^{(t)}\le w^{(t)}$, its star sums are at most $m$. By \eqref{eq:allsteps} and (T2) those of $R_t$ are at least $(1-\varpi)\rho_t(n-\card X)-4P(\Lambda_*)\ge\frac12\rho_tn\ge\frac m{32}$. They are at most $m$.

\smallskip\emph{Condition} (G2). Let $\theta,s$ be given with $\sum_E\sin^2(\theta(e)-s\cdot\delta(e))>n^{2-b/100}$. We may assume $\theta\in[0,2\pi)^V$. Replace $\theta$ and $s$ by points of the grids at distance at most $2\pi/n^2$ and $1/n^2$ in each coordinate. Each angle changes by at most $20/n^2$, and $\abs{\sin^2x-\sin^2x'}\le\abs{x-x'}$. So the sum over $E$, and the sum over
$R_t$, change by at most $20$. By \eqref{eq:allsteps}, (T1) and \eqref{eq:room}
\[
\begin{aligned}
   \sum_{e\in R_t}\sin^2(\theta(e)-s\cdot\delta(e))&\ge(1-\varpi)\rho_t\big(n^{2-b/100}-20\big)-4P(\Lambda_1)-20\\
   &\ge\tfrac1{64}n^{1+b-b/100}-Cn^{1+b/1000}\ell\ge A\,n\ell .
\end{aligned}
\]

\smallskip\emph{Condition} (G3). Let $S,S'$ be as in (G3), $S\neq\emptyset\ne S'$, and let $6x$ be the function in (T3). As $\mu^{(t)}\le w^{(t)}$ and $w^{(0)}\le29$, the sum in (G3) is at most
\[
  6\sum_ex_ew^{(t)}_e\le2\rho_t\cdot29\card S\card{S'}+24P(\Lambda_{S,S'})\le\frac{8m}n\card S\cdot An^{1-b/300}+C\ell\,n^{b/1000}\cdot n^{b/1000}\card S\le\eta m\card S .
\]
In the first step we used that a pair of letters of different types lies in one cell.

\smallskip\emph{Condition} (G4). This is \cref{lem:gapR} below.

\smallskip\emph{Condition} (G5). For $R=R_t$ let $N,c,s$ be the sums in \eqref{eq:balance}. By (T2), \eqref{eq:allsteps} and (S4) we have $\abs s\le\rho_tn^{1-b/300}+2(\varpi\rho_tn+4P(\Lambda_*))\le\eta m$ and $c\ge-\eta m$, while $N\ge\frac m{32}$. So \eqref{eq:balance} gives (G5).

\smallskip\emph{Condition} (G6). This is \cref{lem:outside} below.

\subsection{The spectral gap}
We need a bound for bilinear forms in terms of rectangles.

\begin{lemma}\label[lemma]{lem:rectangles}
Let $D$ be a real $n\times n$ matrix and $a>0$ such that $\big(\sum_{i\in S,j\in S'}D_{ij}\big)^2\le a\card S\card{S'}$ for all sets $S$ of rows and $S'$ of columns. Then $\abs{\sum_{i,j}D_{ij}x_iy_j}\le2\ell\sqrt a\,\abs x\abs y$ for all $x,y\in\R^n$, with Euclidean norms.
\end{lemma}
\begin{proof}
First let $l\in\R^n$ and $a'>0$ with $(\sum_{i\in S}l_i)^2\le a'\card S$ for all $S$. Let $l_1\ge\dots\ge l_g$ be the positive entries. Then $(jl_j)^2\le(l_1+\dots+l_j)^2\le a'j$, so $l_j^2\le a'/j$. The same holds for the negative entries. Hence $\sum_il_i^2\le2a'(1+\frac12+\dots+\frac1n)\le2a'\ell$.

For a set $S'$ of columns let $l_i=\sum_{j\in S'}D_{ij}$. By the first part with $a'=a\card{S'}$, $\sum_il_i^2\le2a\ell\card{S'}$. Let $\abs x=1$ and $l'_j=\sum_ix_iD_{ij}$. Then $(\sum_{j\in S'}l'_j)^2=(\sum_ix_il_i)^2\le2a\ell\card{S'}$ for every $S'$. The first part with $a'=2a\ell$ gives $\sum_j(l'_j)^2\le4a\ell^2$.
\end{proof}

\begin{lemma}\label[lemma]{lem:gapR}
For $t<j_0$ and every $y\in\R^V$ there is a real gauge $\gamma$ with $m_t\sum_v(y_v-\gamma_v)^2\le64\sum_{e\in R_t}y(e)^2$.
\end{lemma}
\begin{proof}
Let $D=R_t-\rho_t\bOne_E$ and $m=m_t$. Let $S,S'$ be non-empty sets of letters of two different types, and let $D(S,S')$ be the sum of $D_{e(v,w)}$ over $(v,w)\in S\times S'$. By (T3) and \eqref{eq:allsteps} $\abs{D(S,S')}\le\varpi\rho_t\card S\card{S'}+24P(\Lambda_{S,S'})$. On the other hand the star sums of $R_t$ and of $\rho_t\bOne_E$ are at most $m$. So $\abs{D(S,S')}\le m\min(\card S,\card{S'})$.
We multiply the two bounds. Since $P(\Lambda_{S,S'})\le P_1\max(\card S,\card{S'})$ with $P_1=C\ell n^{b/1000}$, and $\rho_tn\le m$,
\[
   D(S,S')^2\le a\card S\card{S'},\qquad a=\varpi m^2+24P_1m .
\]
By \cref{lem:rectangles} the three bilinear forms of $D$ between different types have norm at most $2\ell\sqrt a=\epsilon_1m$, where $\epsilon_1=2\ell(\varpi+24P_1/m)^{1/2}$ tends to $0$, uniformly in $t$.

Let $\gamma$ be the real gauge for which $y'=y-\gamma$ has the same sum $\sigma$ over each type. Then
\[
   \sum_{e\in R_t}y(e)^2=\sum_v(y_v')^2\deg_{R_t}(v)+2\sum_{\{v,w\}}R_t(e(v,w))\,y_v'y_w' ,
\]
where the second sum is over the pairs of letters of different types. We replace $R_t$ there by $\rho_t\bOne_E+D$, and $\bOne_E$ by $1-\bOne_{\Om\setminus E}$. The constant $1$ gives $2\rho_t\cdot3\sigma^2\ge0$. The cells outside $E$ contribute at most $2\rho_t\card X\abs{y'}^2$, because each letter lies in at most $\card X$ of them. The part with $D$ is at most $2\epsilon_1m\abs{y'}^2$. By (G1)
\[
   \sum_{e\in R_t}y(e)^2\ge\Big(\frac m{32}-2\rho_t\card X-2\epsilon_1m\Big)\abs{y'}^2\ge\frac m{64}\abs{y'}^2 .\qedhere
\]
\end{proof}

\subsection{Distance to the span}\label{sec:outside}
Let $\kappa\in\cR$ be remote and $s\in[-\frac12,\frac12]^d$. Put $\beta_e=\frac12\rep{\kappa(e)}{2\pi}-s\cdot\delta(e)$ on $E$. So $\abs\beta\le2$ for large $n$. Let $\hat\beta$ be the orthogonal projection of $\beta$ to the space of functions on $E$ with star sums $0$. Then $\hat\beta=\beta+\hat y(\cdot)$ with $\hat y\in\R^V$.

\begin{lemma}\label[lemma]{lem:flat}
For large $n$, $\abs{\hat\beta}\le B_0:=23$ on $E$.
\end{lemma}
\begin{proof}
The function $-\hat y(\cdot)$ is the projection of $\beta$ to the additive functions. So $\sum_E\hat y(e)^2\le\sum_E\beta_e^2\le4n^2$. After subtraction of a gauge, $\sum_v\hat y_v^2\le8n$ by \eqref{eq:gapE}. Consider the star sum of $\hat\beta$ at $v$. It gives
\[
   (n-\card X)\abs{\hat y_v}\le\sum_{e\ni v}\abs{\beta_e}+\sum_w\abs{\hat y_w}\le2n+\sqrt{2n}\sqrt{8n}=6n ,
\]
where $w$ runs over the letters of the other two types. So $\abs{\hat y_v}\le7$ and $\abs{\hat\beta}\le2+21$.
\end{proof}

The tests (T4) are the following, for all remote $\kappa\in\cR$ and all $s\in\mathsf S$. The first is $x_e=\bOne_E\hat\beta_e^2/B_0^2$. The others depend on the current set $R_t$. For $v\in V$ let
\[
    h_t(v)=\sum_{e\in R_t,\,e\ni v}\hat\beta_e,\qquad\sigma_t(v)^2=\sum_{e\in R_t,\,e\ni v}\hat\beta_e^2 .
\]
By \eqref{eq:parityidentity} $h_{t+1}(v)-\frac12h_t(v)$ is $\frac12\sum a_e\hat\beta_eT_e+\frac14\sum a_e\hat\beta_e(T_e^2-2)$, where the sums are over the cells $e\in R_t$ with $e\ni v$ and $\mu_e=1$ or $\mu_e=2$ respectively. We apply the two deviation bounds in the proof of \cref{lem:onestep} with $\lambda=\frac1{C_1}$ to the coefficients $x'_e=a_e\hat\beta_e/\sigma_t(v)$, if $\sigma_t(v)\ne0$. Here
$\abs{x'}\le1$ and $\sum\mu_e(x'_e)^2\le2$. The additional term is $\frac{C_1}m\sum\mu_e\abs{x'_e}\le\frac{2C_1\sqrt n}{8n}\le1$, since it occurs only for $t=0$. Thus, outside an event of probability at most $4\ee^{-\Lambda_*}$,
\begin{equation}\label{eq:startest}
    \big|h_{t+1}(v)-\tfrac12h_t(v)\big|\le D\,\sigma_t(v),\qquad D:=C_1(Q\ell+\Lambda_*)+3 .
\end{equation}
The number of these tests is at most $n^C(n^2+1)^d(1+3n)$.

\begin{lemma}\label[lemma]{lem:outside}
For $t<j_0$, every $\kappa\in\cR$ that is not spanned, every $s\in[-\frac12,\frac12]^d$ and $y\in\R^V$
\[
   \sum_{e\in R_t}\big(\beta_e+y(e)\big)^2\ge n^{b/200} .
\]
\end{lemma}
\begin{proof}
First let $s\in\mathsf S$. Put $\mathsf W=\sum_E\hat\beta_e^2$, $P=P(\Lambda_*)$ and $U_t=(\frac12+2\epsilon)^t\mathsf W+4PB_0^2$. By (S3) $\mathsf W\ge n^{1+b/100}/(Ck)$. The first test in (T4) gives
\[
   (1-\varpi)\rho_t\mathsf W-4PB_0^2\le\sum_{e\in R_t}\hat\beta_e^2\le U_t .
\]
We claim $\sum_vh_t(v)^2\le72D^2U_t$. For $t=0$ the left side is $0$. By \eqref{eq:startest} and $(\frac12x+x')^2\le\frac38x^2+3(x')^2$
\[
   \sum_vh_{t+1}(v)^2\le\frac38\sum_vh_t(v)^2+3D^2\sum_v\sigma_t(v)^2\le27D^2U_t+9D^2U_t=36D^2U_t\le72D^2U_{t+1},
\]
since $\sum_v\sigma_t(v)^2=3\sum_{R_t}\hat\beta_e^2\le3U_t$ and $U_{t+1}\ge\frac12U_t$.

Let $y\in\R^V$ and let $\gamma$ be the gauge of \cref{lem:gapR}. By \eqref{eq:exchange} $\sum_{R_t}\hat\beta_ey(e)=\sum_v(y_v-\gamma_v)h_t(v)$, because $y(e)=(y-\gamma)(e)$. With $m=m_t$ and $x^2=\sum_v(y_v-\gamma_v)^2$, $x\ge0$, we get
\[
  \sum_{e\in R_t}(\hat\beta_e+y(e))^2\ge\sum_{e\in R_t}\hat\beta_e^2-2x\Big(\sum_vh_t(v)^2\Big)^{1/2}+\frac m{64}x^2\ge\sum_{e\in R_t}\hat\beta_e^2-\frac{64}m\sum_vh_t(v)^2 .
\]
Since $D^2/m\le C\ell^2n^{-b}$, the last term is at most $\frac14U_t$ for large $n$. Hence the sum is at least $\frac12\rho_t\mathsf W-6PB_0^2$. Here $\rho_t\mathsf W\ge\frac{m_t}{16n}\cdot\frac{n^{1+b/100}}{Ck}\ge\frac{n^{b/100}}{8C}$, as $m_t\ge2k$, and $P\le C\ell n^{b/1000}$. So for large $n$ the sum is at least $4n^{b/200}$. As $\hat\beta-\beta$ is additive and
$y$ is arbitrary, the same holds with $\beta$ in place of $\hat\beta$.

For general $s$ choose $s'\in\mathsf S$ with $\abs{s_i-s_i'}\le n^{-2}$. Then $\beta$ changes by at most $dn^{-2}$ at each cell. By $(x+h)^2\ge\frac12x^2-h^2$ the sum for $s$ is at least $2n^{b/200}-d^2n^{-2}$.
\end{proof}

So all conditions of \cref{def:good} hold, and \cref{thm:halving} can be applied at every step. This completes the proof of \cref{prop:descent}, and with \cref{prop:selection} also that of \cref{thm:middle} for even $k$.

\begin{remark}
The normalization by $\sigma_t(v)$ in \eqref{eq:startest} is essential. A fixed test at each letter would give an error of constant order at every letter, hence a term of order $n/m$ in the last estimate. This is too large when $k$ is a small power of $n$.
\end{remark}

\section{Small even degrees}\label{sec:small}

\subsection{Statement}
In this section we prove the following theorem.

\begin{theorem}\label[theorem]{thm:small}
There are an absolute constant $\zeta\in(0,\frac1{100})$ and an integer $n_0$ such that every Latin square of order $n\ge n_0$ has a $k$-plex for every even $k$ with $0\le k\le n^\zeta$.
\end{theorem}

The plex will be a union of $k/2$ pairwise disjoint duplexes. The duplexes are constructed one after the other, by the method of~\cite{VineDuplex}. That article constructs a single duplex. Its first part, which is the longest, chooses in the square a set $\Xi$ of cells and some auxiliary objects. The second part constructs the duplex. We keep the first part fixed and repeat the second
part several times, each time avoiding the cells that have been used.

\begin{proposition}\label[proposition]{prop:avoid}
There are an absolute constant $\zeta\in(0,\frac1{100})$ and $n_0$ such that every Latin square of order $n\ge n_0$ has a set $\Xi$ of cells with the following property. Let $\cZ$ be a set of cells that contains at most $n^\zeta$ cells of each row, each column and each symbol, and suppose $\card{\cZ\setminus\Xi}\le n^{0.46}$. Then there is a duplex $\cD$ with $\cD\cap\cZ=\emptyset$ and
$\card{\cD\setminus\Xi}\le n^{0.45}$.
\end{proposition}

\begin{proof}[Proof of \cref{thm:small} from \cref{prop:avoid}]
Let $k=2a$ with $2a\le n^\zeta$. Construct duplexes $\cD_1,\dots,\cD_a$ successively. If $\cD_1,\dots,\cD_i$ with $i<a$ are given and $\card{\cD_j\setminus\Xi}\le n^{0.45}$ for $j\le i$, apply \cref{prop:avoid} to their union $\cZ$. It has at most $2i\le n^\zeta$ cells in each row, column and symbol, and at most $in^{0.45}\le n^{0.46}$ cells outside $\Xi$. The union of $a$ pairwise disjoint duplexes is a $2a$-plex.
\end{proof}

It is important that $\Xi$ does not depend on $\cZ$. Without the condition on $\cZ\setminus\Xi$ we could not prove the proposition.

The rest of this section proves \cref{prop:avoid}. It has to be read together with~\cite{VineDuplex}. We use the notation of that article, except that the set of all cells is still denoted by $\Om$. Numbers such as Lemma~6.8 or (6.5) with the reference~\cite{VineDuplex} refer to it, and so do the labels (M), (F$'$), (F$''$), (R), (E1)--(E9) and (H1)--(H3). In this section angles are in $\T=\R/\Z$. The letters $\sigma$, $\beta$, $\gamma$, $\kappa$, $s$ and $\ell$ have the meanings of that article, which are recalled below, and not those of the other sections. First we recall what is used.

\subsection{What is taken from the article on duplexes}\label{sec:quoted}
The proof there uses small exponents
\[
  \sigma,\ \Delta,\ s_0,\ \beta=s_0/10^6,\ \gamma=\beta/10^5,\ \kappa=\gamma/10^4,\ \upsilon=\kappa/100
\]
with $\Delta\le\sigma/10^5$ and $s_0=\Delta/10^6$, for which there are three sets of values \LD{Section~2.2}. Which set is in force depends on the square. \emph{We let $\zeta$ be one tenth of the smallest of the three values of $\gamma$.} So $\zeta\le\gamma/10$ in all cases, and $\zeta<10^{-20}$. The layers have exponents $s_i=\min(s_0+i\beta,0.34)$.

\emph{The fixed part.} \LD{Sections~4--7} construct the following objects, which depend only on the square.
\begin{itemize}
\item A core, that is, a set $Z$ of at most $n^{1-\sigma}$ letters and a set $H$ of cells without letters in $Z$, and further data. The letters outside $Z$ are called principal. If $A\subseteq V$ and $R'\subseteq\Om$ satisfy $\card A\le n^{0.40}$, $\card{R'}\le n^{1.40}$, and each principal letter outside $A$ lies in at most $10^{-8}n$ cells of $R'$, then the set of all cells of $H\setminus R'$ without letters in $A$ is
called a \emph{masked domain} \LD{Definition~4.1}. The tools of \LD{Section~3} apply to masked domains, in particular \LD{Lemma~3.2 and (3.2)}.
\item Sets $R=\bigcup_iR_i$ of cells and $X=\bigcup_iX_i$ of letters, divided into layers $0\le i\le I$, with $\card X\le n^{0.35}$, $\card R\le n^{1.35}$, and with the more precise bounds \LD{(6.8)}. A set $F$ of cells, the centres, with $\card F\ge n^{2-\upsilon/2}$.
\item The set $D$ of the cells of $H\setminus R$ without letters in $X$, which is a masked domain; the set $S$ of the cells outside $H\cup R$ without letters in $X$ that contain a letter of some centre; and $\Xi=D\cup S$. For a letter $v\in Z'=Z\setminus X$ the set $S_v$ consists of the cells of $S$ in which $v$ is the only letter of $Z'$. By
\LD{Lemma~5.1} $\card{S_v}\ge n^{1-\upsilon}$, and a principal letter lies in at most $n^{1-\sigma}$ cells of $S$.
\item Phases $\phi_1,\dots,\phi_\ell$ with lifts $\delta_1,\dots,\delta_\ell$ on $\Xi$, where now $\ell<4\log n$ is the length of this list. For $x\in\R^\ell$ put $z_x=\sum x_i\delta_i$. Let $\norm z_{/\Xi}$ be the seminorm $\cN_\Xi$ of \cref{sec:tools}. A linear map $\cQ_\Xi$ chooses a representative of $z$ modulo additive functions. With $s=s_I$
\begin{equation}\label{eq:LDsup}
   \norm{\cQ_\Xi z}_{1}\le n^\upsilon\norm z_{/\Xi},\qquad\norm{\cQ_\Xi z_x}_\infty\le C\ell n^{-1-s}\norm{z_x}_{/\Xi}\quad(x\in\R^\ell) .
\end{equation}
These are \LD{(6.1) and (6.5)}. The space $\cV_\Xi$ is the real span of those functions $\cQ_\Xi z_x$ with $x\in\Z^\ell$ for which $\norm{z_x}_{/\Xi}\le n^{1+\gamma}$.
\item If $A$ is a set of at most $n^{s-\beta/10}$ letters, then every phase $\theta$ with $\sum\tn{\theta(e)}^2\le n^{1+\gamma/5}$, where the sum is over the cells of $\Xi$ without letters in $A$, is near a combination of the $\phi_i$ with coefficients in $\{0,1,-1\}$ \LD{Proposition~6.7(ii)}.
\item For each letter a signature and a load $c_v\ge0$. Signatures take values in a compact group, in which for each layer $i$ certain small sets, called boxes, are defined. \LD{Lemma~7.4} says that, for $i\ge1$, the cells of three families occupy at most $n^{1-3s_{i-1}+300\beta}$ boxes of level $i$. It holds for every subfamily of these families.
\end{itemize}

\emph{The variable part.} For most centres $f$ there is a small set $T$ of cells outside $\Xi$, the \emph{patch}, which imitates the weight $\Phi_f$ outside $\Xi$ \LD{Proposition~8.1}. In particular $\card T\le n^{0.45}$, $\deg_T(v)\le2$ for all letters $v$, with equality for $v\in X$, and at most $n^{s-\beta/10}$ letters outside $X$ have degree $2$. Let
\[
   \mathsf r_v=2-\deg_T(v),\quad A=\{v\notin X:\mathsf r_v=0\},\quad A_1=\{v\notin X:\mathsf r_v\le1\},
\]
and let $\Xi'$ be the set of the cells of $\Xi$ without letters in $A$. Then there is a positive weight on $\Xi'$ with star sums $\mathsf r_v$ that satisfies congruences for all $\phi_i$ \LD{Proposition~9.1}. From it one obtains by an asymptotic formula for weighted perfect matchings \LD{Theorem~10.1} a set $T'\subseteq\Xi'$ of cells in which each letter $v$ has degree $\mathsf r_v$.
The duplex is $T\cup T'$.

\emph{The changes.} Now let $\cZ$ be as in \cref{prop:avoid} and put
\[
   Y=\cZ\setminus\Xi,\quad J=\cZ\cap\Xi,\qquad\text{so}\quad\card Y\le n^{0.46},\quad\card J\le n^{1+\zeta},\quad\deg_\cZ(v)\le n^\zeta\ (v\in V) .
\]
We show that the patch can be chosen disjoint from $Y$, and that the weight can be chosen to vanish on $J$.

\subsection{The patch}
\begin{lemma}\label[lemma]{lem:patch}
\LD{Proposition~8.1} remains true if we require in addition that $T\cap Y=\emptyset$.
\end{lemma}
\begin{proof}
We go through \LD{Section~8}. There $\cO_f$ is the set of the cells outside $\Xi$ that contain a letter of the centre $f$. First we exclude all centres that have a common letter with a cell of $Y$. There are at most $3n\card Y\le3n^{1.46}$ of them. This set is negligible in the sense of that section, where at most $n^{2-4\upsilon/5}$ centres are allowed. For the other centres $\cO_f\cap Y=\emptyset$.

We change one definition. A \emph{candidate} of level $i$ is now a cell \emph{outside $Y$} that is a candidate in the old sense. The sets $R_i,X_i$, the levels, the signatures, the boxes, the loads and the marks are not changed. \LD{Lemma~8.2}, that all cells of $\cO_f$ are candidates, still holds, by the exclusion just made.

The notions ``exceptional'', ``normal'', ``abundant'', ``pivot'', ``scarce'' and ``defective'' are defined in terms of collections of candidates, and now refer to the smaller collections. If the cell $g$ through $v$ and $y$ in \LD{Definition~8.3} belongs to $Y$, then $g$ is neither in $\Xi$ nor a candidate, and $e$ does not belong to $\cA(y,\tau,i)$. So a particular cell may change its status. For example, a normal cell can become exceptional. We check that the estimates of that section are still valid. They use only the following bounds.
\begin{itemize}
\item \emph{Upper bounds for numbers of candidates, or of cells of $R_i$ and of cells with a letter in $X_i$.} These occur in the exclusions (E1), (E2), (E6), (E7) and (E9), and they hold for subsets.
\item \emph{Upper bounds of the form (number of boxes) $\times$ (threshold).} A box contains fewer than $N_i$ exceptional cells of a given mark and level, at most $3N_i$ pivots and at most $30N_i^2$ scarce cells. These follow from the definitions, for any collection. For $i\ge1$ the number of occupied boxes is bounded by \LD{Lemma~7.4}. This gives (E3) for $i\ge1$, and (E4), which concerns only $i\ge1$, with the same numbers. For $i=0$ the two places in (E3) are cells of $R_0$ with a common letter outside $X_0$, so (E3) excludes at most $27\card{R_0}n^{1-\Delta}$ centres, as before. We turn to (E8). By (E6), which is unchanged, a double pivot is the pivot of two free demands, and free cells contain no marks. The
number $d_i(u)$ of candidates of level $i$ with pivot $u$ is less than $n^{0.50+s_i+2\beta}$, because $u$ is not a mark, and the number of pivots is at most (number of boxes) $\times3N_i$. For $i=0$ one uses the degrees in $R_0$. So (E8) holds with the same numbers.
\item \emph{\LD{Lemma~8.4} on defective cells of level $0$.} Its proof uses three properties of the collection: the number of boxes is at most $nK$, a letter lies in at most $n^{1-\Delta}$ cells, and at most $K^2$ scarce cells have a value that is a neighbour of a given element. All three hold for every subcollection. This gives (E5).
\end{itemize}
Lower bounds for collections are used only as they are given by the definitions: a normal cell has at least $N_i$ candidates in its box, an abundant box contains $N_i$ disjoint ones, and so on. In \LD{Section~8.4} there are two arguments about pivots. A pivot of an exceptional cell is not a mark, since otherwise $10N_i$ exceptional cells of the same mark would have signatures in $4$ boxes. The pivot of a demand of $f$ is not in $f$, since otherwise
$10N_i$ cells of the collection would belong to $\cO_f$, contrary to (E2). Both remain valid. For a demand of $f$ the partner is a cell of $\cO_f$ or of $\Xi$. So it is not in $Y$, and the demand belongs to its collection as before.

\emph{Tokens.} These are the cells of $\cO_f$ with a letter in $X_0$. Here \LD{Proposition~8.5} has to be proved with the additional property $T_0\cap Y=\emptyset$. A \emph{role cell} at $v\in X_0$ is a cell through $v$ whose other two letters are good. We now require in addition that it is not in $Y$. Since the tokens of $f$ are not in $Y$, a token that was a role cell is still one. At each letter at most $n^\zeta$ role cells are lost. We go through the cases.
\begin{itemize}
\item \emph{Case} (M). The role cells at $v$ are divided into at most $n^{0.46}$ classes. So at most $n^{0.86}$ of them are in classes with at most $n^{0.40}$ elements. This count does not depend on the set of role cells.
\item \emph{Case} (F$''$). Rare options are defined in \LD{Section~5.1}, before $\cZ$ is given, and are not changed. Consider a charge that occurs for more than $n^{0.40}$ options at $v$ but for at most $\frac12n^{0.40}$ role cells. More than half of its options contain a letter that is not good, or are in $Y$. There are at most $2n^{0.51}+n^\zeta$ such options at $v$. So all these charges together occur for at most $2n^{0.51}+n^\zeta$ role cells, and the number of excluded
centres remains negligible.
\item \emph{Case} (R). The chains consist of cells with three cold letters. They are chosen greedily among at least $\frac14n^{1.86}$ cells. We also forbid the at most $n^{0.46}$ cells of $Y$. The count of the poor role cells is valid for every set of role cells.
\item \emph{Case} (F$'$). A role cell is rare if at most $n^{0.40}$ role cells at the same letter have its charge. Role cells are options, so a role cell that is a rare option is still rare. In particular the two tokens at $v_*$ are rare. The properties (a)--(d) of flexible pairs and the count of the excluded centres refer only to role cells. The set $\cK_f$ consists of tokens, which are not in $Y$.
\end{itemize}

\emph{Realization.} In \LD{Section~8.7} every cell of $T$ is a candidate, a role cell, a cell of a chain or a token. So it is outside $\Xi\cup Y$. The forbidden letters, the degrees and the properties (i)--(iv) are treated as before.
\end{proof}

\subsection{Stability of the norms}
In the following lemma $J$ and $A$ are arbitrary sets with the stated properties. For $J=\emptyset$ it is \LD{Lemma~6.8}.

\begin{lemma}\label[lemma]{lem:stability}
Let $A\subseteq V$ with $\card A\le n^{s-\beta/10}$, and let $J\subseteq\Xi$ have degree at most $n^\zeta$ at each letter. Let $\Xi''$ be the set of the cells of $\Xi\setminus J$ without letters in $A$. Then $\norm{z_x}_{/\Xi}\le2\norm{z_x}_{/\Xi''}$ for all $x\in\R^\ell$, if $n$ is large.
\end{lemma}
\begin{proof}
Let $W=\Xi\setminus\Xi''$. Every letter outside $A$ lies in at most $w_0:=\card A+n^\zeta$ cells of $W$, and $\card W\le n\card A+n^{1+\zeta}$. Let $z=\cQ_\Xi z_x$ and $g=\norm z_{/\Xi}=\norm{z_x}_{/\Xi}$. By \eqref{eq:LDsup} $\norm z_{1,\Xi}\le n^\upsilon g$. Let $a\in\R^V$ be optimal on $\Xi''$, that is, $\sum_{\Xi''}\abs{z_e-a(e)}=\norm z_{/\Xi''}$. Since this is at most $\norm z_{1,\Xi}$,
\begin{equation}\label{eq:stabone}
   \sum_{e\in\Xi''}\abs{a(e)}\le2n^\upsilon g .
\end{equation}

Let $D''=D\cap\Xi''$. This is a masked domain: remove the letters of $X\cup A$ and the cells of $R\cup J$, where $\card{X\cup A}\le n^{0.40}$, $\card{R\cup J}\le n^{1.35}+n^{1+\zeta}\le n^{1.40}$, and the degrees of $J$ are at most $n^\zeta$. The function $a(\cdot)$ is additive on $D''$. By \LD{Lemma~3.2} $a$ agrees on the active letters of $D''$, up to a real gauge, with the potentials of $a(\cdot)|_{D''}$. Subtract this gauge from $a$ at all letters. The
numbers $a(e)$ do not change. Then \LD{(3.2)} and \eqref{eq:stabone} give $\sum\abs{a_y}\le Cn^{-1+\upsilon}g$, where $y$ runs over the active letters, which are the principal letters outside $X\cup A$.

Let $v\in Z'\setminus A$. The other two letters of a cell of $S_v\cap\Xi''$ are active, and $\card{S_v\cap\Xi''}\ge n^{1-\upsilon}-w_0\ge\frac12n^{1-\upsilon}$. So
\[
   \tfrac12n^{1-\upsilon}\abs{a_v}\le\sum_{e\in S_v\cap\Xi''}\Big(\abs{a(e)}+\sum_{y\in e\setminus v}\abs{a_y}\Big) .
\]
The sets $S_v$ are disjoint, and each $y$ lies in $n$ cells. Summing over $v$ we get $\sum_{v\in Z'\setminus A}\abs{a_v}\le n^{-1+3\upsilon}g$.

Finally put $a_v=0$ for $v\in A\cup X$. No cell of $\Xi''$ contains such a letter. So $\sum_{v}\abs{a_v}\le2n^{-1+3\upsilon}g$, and
\[
   g\le\sum_{e\in\Xi}\abs{z_e-a(e)}\le\norm z_{/\Xi''}+\sum_{e\in W}\abs{z_e}+\sum_{e\in W}\abs{a(e)} .
\]
By \eqref{eq:LDsup} the second term is at most $(n\card A+n^{1+\zeta})\,C\ell n^{-1-s}g\le C\ell(n^{-\beta/10}+n^{\zeta-s})g$. The third is at most $\sum_{v\notin A}\abs{a_v}w_0\le2n^{-1+3\upsilon}(n^{0.34}+n^\zeta)g$. As $\zeta<s_0\le s$, both together are at most $\frac g2$ for large $n$. Since $\norm z_{/\Xi''}=\norm{z_x}_{/\Xi''}$, the lemma follows.
\end{proof}

\subsection{The weights}
Fix a centre $f$ that fits $\cV_\Xi$ in the sense of \LD{Definition~5.2}, has a patch $T$ as in \cref{lem:patch}, and in case (M) satisfies \LD{(9.1)}. Such a centre exists: at least half of the at least $n^{2-\upsilon/2}$ centres fit, and the other conditions fail for at most $2n^{2-3\upsilon/4}$ centres. Define $\mathsf r,A,A_1,\Xi'$ as above and put
\[
   \Xi''=\Xi'\setminus J,\qquad D''=D\cap\Xi'',\qquad S''=S\cap\Xi'' .
\]
As in \cref{lem:stability} the set $D''$ is a masked domain.

\begin{lemma}\label[lemma]{lem:newweights}
\LD{Proposition~9.1} holds with $\Xi''$ and $D''$ in place of $\Xi'$ and $D'$.
\end{lemma}
\begin{proof}
We indicate the changes in the proof. The centre $f$ may be in $J$, since $\Phi_f$ is only used as an integral weight.

\emph{Comparison with $\Phi_f$.} \LD{Lemma~9.2} concerns a weight $p^0$ on the whole set $\Xi$ and is not changed. We recall that $0\le p^0\le n^{-1+22\kappa}$.

\emph{Star sums.} \LD{Lemma~9.3} constructs from $p^0$ a weight $p^1$ on $\Xi'$ with star sums $\mathsf r_v$. We do the same on $\Xi''$. For $v\in Z'\setminus A$ the weight of $S_v\cap\Xi''$ under $p^0$ is at least $2-(\card A+n^\zeta)n^{-1+21\kappa}\ge2-n^{-0.6}$, as it was there. For a principal letter outside $X\cup A$ the cells of $J$ reduce the sum $\sum_{e\ni v}\rho_e=n$ by at most $7n^\zeta$, which is
absorbed in the error $O(n^{1-\beta})$. Since $D''$ is a masked domain, the star sums can be corrected on $D''$ with the same bound. So \LD{(9.4)} holds on $\Xi''$. In \LD{(9.5)}, where $p^1$ is extended by $0$, there is one new contribution, from the cells of $J$ without letters in $A_1$. Let $z\in\cV_\Xi$. Then $z=\cQ_\Xi z$, and by \eqref{eq:LDsup} this contribution is at most
\[
   \sum_{e\in J}p^0_e\abs{z_e}\le n^{1+\zeta}\cdot n^{-1+22\kappa}\cdot C\ell n^{-1-s}\norm z_{/\Xi}\le n^{-1-\beta}\norm z_{/\Xi} ,
\]
because $s\ge s_0=10^6\beta$ and $\zeta+22\kappa<\beta$. The cells of $J$ with a letter in $A_1$ were already estimated there. So (9.5) holds with the bound $2n^{-1-\beta/40}\norm z_{/\Xi}$.

\emph{The test.} In \LD{Lemma~9.4} let $\tau_i$ be defined with the sum over $\Xi''$, and assume $\norm{\sum x_i\zeta_i}_{/\Xi''}<\frac14n^{1+\gamma}$, where $\zeta_i=\cQ_\Xi\delta_i$. By \cref{lem:stability}, used in place of \LD{Lemma~6.8}, $\norm{\sum x_i\zeta_i}_{/\Xi}<\frac12n^{1+\gamma}$. The rest of the proof concerns sums over $\Xi$, $T$ and $\cO_f$ and is not changed. The factor $2$ in (9.5) is harmless.

\emph{Transfer.} The last step uses duality on the set of cells where the weight is supported. It holds for $\Xi''$ in the same way.
\end{proof}

\subsection{The matching}
\begin{proof}[Proof of \cref{prop:avoid}]
Suppose the proposition is false for the set $\Xi$ described above. Then there are squares of arbitrarily large orders $n$ and sets $\cZ$ for which there is no such duplex. We follow \LD{Sections~10.2 and~10.3}, where the law $\mu$ on triples of copies of letters is now defined by the weight of \cref{lem:newweights}. It lives above $\Xi''$. We check the three hypotheses of \LD{Theorem~10.1}.

(H1) \LD{Lemma~10.2}. The cells of $J$ have to be counted among those that are not ordinary. They are at most $n^{1+\zeta}$, which is smaller than the bound $n^{2-\sigma/2}$ for their number. Nothing else changes.

(H2) \LD{Lemma~10.3}. The costs are taken on $D''$, which is a masked domain, and the lower bound for the weight holds on $\Xi''$.

(H3) \LD{Lemma~10.4}. For the phase $\theta$ of a central stationary point one has $\sum_{\Xi''}\tn{\theta(e)}^2\le Cn^{1+9\kappa}\log n$. To conclude that $\theta$ is near a combination of the $\phi_i$ one needs a bound for the sum over all cells of $\Xi$ without letters in $A$. The cells of $J$ contribute at most $\frac14\card J$. So
\[
   \sum_{e\in\Xi'}\tn{\theta(e)}^2\le Cn^{1+9\kappa}\log n+\tfrac14n^{1+\zeta}\le n^{1+\gamma/5},
\]
since $\zeta\le\gamma/10$. \LD{Proposition~6.7(ii)} applies. The remaining estimates concern the domain $D''$ and the support of $\mu$.

\LD{Lemma~10.5} on the signed laws uses only (H1)--(H3) and the structure of copies. So the argument at the end of \LD{Section~10.3} applies. It shows that for large $n$ there is a perfect matching of the copies whose triples lie above different cells. Let $T'$ be the set of these cells. Then $T'\subseteq\Xi''$, and $\cD=T\cup T'$ is a duplex. We have $T'\cap\cZ=\emptyset$ since $T'\subseteq\Xi\setminus J$, and $T\cap\cZ=\emptyset$ since $T$ is disjoint
from $\Xi$ and $Y$. Finally $\cD\setminus\Xi=T$ has at most $n^{0.45}$ elements. This contradicts the choice of the squares.
\end{proof}

\section{Odd orders}\label{sec:odd}

In this section $n$ is odd, and we prove \cref{prop:selection} for all integers $k$ with $n^b\le k\le n$. In \cref{sec:weights} the weight $q$ was a sum of $k/2$ functions $\Phi_f$. For odd $k$ we need another integral weight. It exists by a divisibility argument, whose core is the following lemma. Angles are in turns, as in \cref{sec:selection}.

\subsection{A parity lemma}
Here the letters are labelled by elements of $\Z/n$, such that in most cells the sum of the labels is a small integer. The lemma determines the sum of all labels.

\begin{lemma}\label[lemma]{lem:parity}
Let $n$ be odd. Let $\psi\colon V\to\Z/n$, and for $i=1,2,3$ let $\mathsf G_i\subseteq V_i$ with $\card{V_i\setminus\mathsf G_i}\le\frac n{50}$. We call the letters in $\mathsf G_1\cup\mathsf G_2\cup\mathsf G_3$ good. Let $j_e$ be an integer for each cell $e$ that contains a good letter, and suppose that
\begin{enumerate}
\item[(a)] $\psi(e)\equiv j_e\pmod n$ for these cells,
\item[(b)] $\sum_{e\ni v}\abs{j_e}\le\Lambda$ for every good letter $v$, where $\Lambda\le\frac n{1500}$,
\item[(c)] $\sum_{e\ni v}j_e=D_i$ for every $v\in\mathsf G_i$, with a number $D_i$ that depends only on $i$.
\end{enumerate}
Then there is an integer $\Sigma$ with $2\Sigma=3n(n-1)+D_1+D_2+D_3$ and $\Sigma\equiv\sum_{v\in V}\psi(v)\pmod n$.
\end{lemma}

For example, in the table of $\Z_n$ with the labels $x$, $y$ and $-z$ for the row $x$, the column $y$ and the symbol $z$, all $j_e$ and $D_i$ vanish. The lemma says that the sum of all labels is $\frac{3n(n-1)}2\equiv0$. For even $n$ the sum of these labels is $\frac n2$, and this is why \cref{lem:total} below fails for even $n$.

\begin{proof}
\emph{Step 1. A subgroup.} Let $\mathsf D_i=\{\psi(v)-\psi(v'):v,v'\in\mathsf G_i\}$. Let $v,v'\in\mathsf G_i$ and let $h\ne i$ be another type. Consider the following permutation of $V_h$. From $y$ go to the third letter $z$ of the cell $e(v,y)$, and from $z$ to the third letter $y'$ of $e(v',z)$. By (a)
\[
   \psi(y')-\psi(y)=\psi(v)-\psi(v')+j_{e(v',z)}-j_{e(v,y)} .
\]
By (b) at most $2\Lambda$ letters $y$ have a non-zero $j$ on the way. Since $2\Lambda+2\cdot\frac n{50}<n$, there is a letter $y$ without this defect such that $y$ and $y'$ are good. So $\mathsf D_i\subseteq\mathsf D_h$ for all $h\ne i$, and all $\mathsf D_i$ are equal to one set $\mathsf H$. Composing two such permutations we find, since $4\Lambda+2\cdot\frac n{50}<n$, that
$\mathsf H$ is closed under addition. So $\mathsf H$ is a subgroup of $\Z/n$. It consists of the multiples of some divisor $g$ of $n$. Let $h_0=n/g=\card{\mathsf H}$.

\emph{Step 2. Remainders.} A good letter lies in a cell with three good letters and $j=0$, since $\Lambda+2\cdot\frac n{50}<n$. Fix such a cell, and let $c_1,c_2,c_3$ be the labels of its letters. Then $c_1+c_2+c_3=0$, and $\psi(v)\in c_i+\mathsf H$ for $v\in\mathsf G_i$. Let $y$ be any letter, of type $i$. At least $0.96n$ cells $e\ni y$ have two good letters besides $y$. For each of them $\psi(y)\in j_e+c_i+\mathsf H$. Let $\xi_y$ be a number of smallest
modulus among these $j_e$. So
\begin{equation}\label{eq:remainder}
   \psi(y)-c_i-\xi_y\in\mathsf H\quad(y\in V_i),\qquad\sum_{y\in V_i}\abs{\xi_y}\le\frac{n\Lambda}{0.96n}\le1.05\,\Lambda .
\end{equation}
For the second statement note that $0.96n\sum_{y\in V_i}\abs{\xi_y}$ is at most the sum of $\abs{j_e}$ over all cells with a good letter of one fixed other type.

\emph{Step 3. Cuts.} For $x\in\Z/n$ let $[x]\in\{0,\dots,n-1\}$ be its representative. For a type $i$ and $t\in\Z/n$ let $\mathsf B_i(t)=\sum_{y\in V_i}[\psi(y)-t]$. Let $v\in\mathsf G_i$, let $h,l$ be the two other types, and let $t,t'\in\Z/n$ with $t+t'=1-\psi(v)$. For a cell $e=\{v,y,z\}$, $y\in V_h$, $z\in V_l$, put $a=[\psi(y)-t]$ and $a'=[\psi(z)-t']$. Then
$a+a'\equiv j_e-1\pmod n$ and $0\le a+a'\le2n-2$. Call $(e,t)$ a \emph{carry} if $a+a'\ne n-1+j_e$. If $j_e=0$ there is no carry. If $j_e>0$ and there is a carry, then $a+a'=j_e-1$, so $0\le a<j_e$. If $j_e<0$ and there is a carry, then $a+a'=2n-1+j_e$, so $n+j_e\le a\le n-1$. In both cases
\begin{equation}\label{eq:carry}
   t=\psi(y)-x\quad\text{in }\Z/n\text{ for an integer }x\text{ with }\abs x\le\abs{j_e},\ j_e\ne0 .
\end{equation}
If no cell $e\ni v$ gives a carry, summation over the star of $v$ and (c) yield
\begin{equation}\label{eq:twocuts}
   \mathsf B_h(t)+\mathsf B_l(t')=n(n-1)+D_i .
\end{equation}

\emph{Step 4. Cuts in the middle.} Let $\mathsf Q_i=\{t\in\Z/n:2t-1-2c_i\in\mathsf H\}$. \emph{Since $n$ is odd}, multiplication by $2$ is bijective on $\Z/n$ and maps $\mathsf H$ onto itself. So $\mathsf Q_i$ is a coset of $\mathsf H$, with $h_0$ elements. Let $v\in\mathsf G_i$, and let $h,l,t,t'$ be as in Step 3. We have
\[
   2t'-1-2c_l=1-2\psi(v)-2t-2c_l\equiv1-2c_i-2c_l-2t=-(2t-1-2c_h)\pmod{\mathsf H} .
\]
So $t\in\mathsf Q_h$ implies $t'\in\mathsf Q_l$. We claim that at most $h_0/100$ elements $t$ of $\mathsf Q_h$ give a carry at some cell of the star of $v$. Let $t\in\mathsf Q_h$ satisfy \eqref{eq:carry} for a cell $e=\{v,y,z\}$. By \eqref{eq:remainder} $g$ divides $2(\xi_y-x)-1$. This integer is odd, so it is not $0$, and $g\le2\abs{\xi_y}+2\abs{j_e}+1\le3(\abs{\xi_y}+\abs{j_e})$. Since $g$ is odd, all possible $x$
for given $e$ are in one class modulo $g$. Their number is at most
\[
  \frac{2\abs{j_e}+1}g+1\le\frac{3\abs{j_e}+3(\abs{\xi_y}+\abs{j_e})}g\le\frac{6(\abs{\xi_y}+\abs{j_e})}g .
\]
Sum over the cells of the star. With (b) and \eqref{eq:remainder} we get at most $12.3\,\Lambda/g\le12.3\,n/(1500g)<h_0/100$.

\emph{Step 5. Almost constant.} There is a number $\mathsf B_*$ with $\mathsf B_2(t)=\mathsf B_*$ for all but at most $h_0/50$ elements $t\in\mathsf Q_2$. Indeed let $x\in\mathsf H$ and write $x=\psi(v)-\psi(v')$ with $v,v'\in\mathsf G_1$. Apply \eqref{eq:twocuts} to $v$ and $(t,t')$, and to $v'$ and $(t+x,t')$, with the same $t'=1-\psi(v)-t$. We get $\mathsf B_2(t)=\mathsf B_2(t+x)$ for all but at most
$h_0/50$ elements $t\in\mathsf Q_2$. Averaging over $x$ and $t$ we find $t_0\in\mathsf Q_2$ with $\mathsf B_2(t_0)=\mathsf B_2(t_0+x)$ for all but at most $h_0/50$ elements $x\in\mathsf H$.

\emph{Step 6. Conclusion.} Let $v_1,v_2,v_3$ be the letters of the cell fixed in Step 2. For $t\in\mathsf Q_2$ put
\[
    s=1-c_1-t\in\mathsf Q_3,\qquad r=1-c_2-s\in\mathsf Q_1,\qquad t'=1-c_3-r=1+2c_2-t\in\mathsf Q_2 .
\]
By Step 4, applied to $v_1,v_2,v_3$, and Step 5 the equations
\begin{gather*}
   \mathsf B_2(t)+\mathsf B_3(s)=n(n-1)+D_1,\qquad\mathsf B_3(s)+\mathsf B_1(r)=n(n-1)+D_2,\\
   \mathsf B_1(r)+\mathsf B_2(t')=n(n-1)+D_3,\qquad\mathsf B_2(t)=\mathsf B_2(t')=\mathsf B_*
\end{gather*}
hold for all but at most $7h_0/100$ elements $t$ of $\mathsf Q_2$. So there is $t$ for which they all hold. Put $\Sigma=\mathsf B_1(r)+\mathsf B_2(t)+\mathsf B_3(s)$. Adding the first three equations we get $2\Sigma=3n(n-1)+D_1+D_2+D_3$. Moreover $\Sigma\equiv\sum_v\psi(v)-n(r+t+s)\equiv\sum_v\psi(v)\pmod n$.
\end{proof}

\subsection{The sum of a phase}
For a phase $\kappa$ let $\mathsf T(\kappa)=\sum_{v\in V}\kappa_v\in\T$. Gauges have $\mathsf T=0$.

\begin{lemma}\label[lemma]{lem:total}
Let $n$ be odd, $\card X\le n/10^4$ and $E=E_X$. Let $z$ be a lift on $E$ of a phase $\kappa$, with all star sums $0$ and $\sum_E\abs{z_e}\le n/10^6$. Then
\[
   \mathsf T(\kappa)\equiv-\tfrac12\,n\,z_f\pmod1
\]
for every cell $f$ with $f\cap X=\emptyset$ and $\abs{n\,z_f}\le10^{-4}$. In particular, if $z=0$ then $\mathsf T(\kappa)=0$.
\end{lemma}
\begin{proof}
Let $f=\{f_1,f_2,f_3\}$ with $f_i\in V_i$, and $\mathsf T_i=\sum_{v\in V_i}\kappa_v$. Let $v\in V_i\setminus X$. All cells containing $v$ are in $E$. Summing $\kappa(e)\equiv z_e$ over them we get $n\kappa_v+\mathsf T_h+\mathsf T_l=0$, where $h,l$ are the other types. So $n(\kappa_v-\kappa_{f_i})=0$ for all $v\in V_i\setminus X$. For every $v\in V_i$ we can write uniquely
\[
    \kappa_v-\kappa_{f_i}\equiv\frac{\psi(v)+\varrho_v}n\pmod1,\qquad\psi(v)\in\Z/n,\quad\varrho_v\in(-\tfrac12,\tfrac12],
\]
and $\varrho_v=0$ for $v\notin X$. For $e\in E$ put
\[
   j_e=n\,z_e-n\,z_f-\sum_{v\in e}\varrho_v .
\]
Since $z_e\equiv\kappa(e)$ and $z_f\equiv\kappa(f)$, this is an integer, and $\psi(e)\equiv j_e\pmod n$.

Call a letter $v$ good if $v\notin X$ and $\sum_{e\ni v}\abs{z_e}\le\frac1{2000}$. The sum of these quantities over all $v$ is $3\sum_E\abs{z_e}$. So the number of letters that are not good is at most $\card X+6000\,\frac n{10^6}\le\frac n{50}$. Let $v$ be good. If $e\ni v$ contains no letter of $X$, then $\abs{j_e}\le\abs{nz_e}+10^{-4}$. Since $j_e$ is an integer, $\abs{j_e}\le1.001\abs{nz_e}$. At most $\card X$ cells containing $v$ meet $X$, and for them
$\abs{j_e}\le\abs{nz_e}+10^{-4}+1$. So
\[
   \sum_{e\ni v}\abs{j_e}\le1.001\Big(\frac n{2000}+\card X\Big)\le\frac n{1500} .
\]
Let $\mathsf P_i=\sum_{v\in V_i}\varrho_v$ and $\mathsf P=\mathsf P_1+\mathsf P_2+\mathsf P_3$. For $v\in V_i\setminus X$ the star sum of $z$ at $v$ is $0$, and $\varrho_v=0$. So $\sum_{e\ni v}j_e=-n^2z_f-(\mathsf P-\mathsf P_i)=:D_i$. Hence \cref{lem:parity} applies. Its conclusion is
$2\Sigma=3n(n-1)-3n^2z_f-2\mathsf P$ with $\Sigma\equiv\sum_v\psi(v)\pmod n$. Therefore
\[
  \mathsf T(\kappa)\equiv n\,\kappa(f)+\frac1n\Big(\sum_v\psi(v)+\mathsf P\Big)\equiv n\,z_f+\frac{\Sigma+\mathsf P}n=n\,z_f+\frac{3(n-1)}2-\frac32\,n\,z_f\pmod1 .
\]
Since $n$ is odd, $\frac{3(n-1)}2$ is an integer.
\end{proof}

\subsection{The weights}
We return to the final state of \cref{prop:final}. Recall the list $\varphi_j,\delta_j$ ($j\le L$), the functions $v_j=\pi\delta_j$, the columns $w_1,\dots,w_d$ in the group generated by the $v_j$, the set $\GG$ and the weight $\bar p$ of \eqref{eq:pbar}, which is defined for every $k$. Let $\kappa_j=\varphi_j-\pot\delta_j$, so that $v_j$ is a lift of $\kappa_j$. Every integral combination of the $v_j$ is then a lift of
the corresponding combination of the $\kappa_j$. Let $\theta_i$ be the phase that corresponds to $w_i$ in this way.

\begin{proposition}\label[proposition]{prop:oddweights}
\cref{lem:weights} holds for odd $n$ and every integer $k$ with $n^b\le k\le n$: for large $n$ there are a weight $p\colon\Om\to\R$ and an integral weight $q\colon\Om\to\Z$ that vanish outside $E$ and have star sums $k$, with $\frac{2k}{5n}\le p_e\le\frac{8k}{5n}$ on $E$ and $\sum_ep_ew_i(e)=\sum_eq_ew_i(e)$ for $i\le d$.
\end{proposition}

With this proposition, the proof in \cref{sec:selectionend} gives \cref{prop:selection} for odd $n$. In the rest of this section we prove the proposition. Put $K_0=\frac nk\,n^{b/22}$.

\begin{lemma}\label[lemma]{lem:exacttest}
Let $n$ be large. Let $z$ be an integral combination of $v_1,\dots,v_L$ with $\cN_E(z)<K_0$, and let $\kappa$ be the corresponding phase. Then $\sum_e\bar p_ez_e\equiv k\,\mathsf T(\kappa)\pmod1$.
\end{lemma}
\begin{proof}
The function $z$ is a combination of the $\delta_j$ plus an additive function, and its star sums are $0$. So \eqref{eq:pula} gives $\sum_e\Phi_f(e)z_e=-n\,z_f$ for $f\in\GG$. By \cref{prop:final}(iii), since $\frac1{22}<\frac1{20}$,
\[
   \abs{n\,z_f-n\,z_g}\le8L\tau K_0=8L\,n^{-b/20+b/22}\le10^{-5}\qquad(f,g\in\GG) .
\]
Since $\pi z=z$, we have $\norm z_1\le P_0K_0\le P_0n^{1-b+b/22}\le n/10^6$. So the mean of $\abs{nz_f}$ over $\GG$ is at most $2\norm z_1/n\le10^{-5}$, and $\abs{nz_f}\le10^{-4}$ for all $f\in\GG$. By \cref{lem:total} $\mathsf T(\kappa)\equiv-\frac12nz_f$ for all $f\in\GG$. These real numbers are smaller than $\frac14$ in modulus and congruent modulo $1$. So they are equal, and with any $f\in\GG$
\[
   \sum_e\bar p_ez_e=\frac k{2\card\GG}\sum_{g\in\GG}(-n\,z_g)=k\cdot\big(-\tfrac12n\,z_f\big)\equiv k\,\mathsf T(\kappa)\pmod1 .\qedhere
\]
\end{proof}

So $\bar p$ satisfies the congruences for combinations of small norm. The next lemma modifies it so that they hold approximately for a given list of functions. It is the argument at the end of \LD{Section~9}, and it uses the following statement \LD{Lemma~9.5}. \emph{Let $\mathsf A$ be a finite abelian group with $\card{\mathsf A}<2^{\mathsf m}$, let $\mathsf Y=-\mathsf Y\ni0$ be a subset, and let $a\in\mathsf A$. Suppose that for each character $\chi$ with $\Real\chi(a)<0$ there is $y\in\mathsf Y$ with
$\Real\chi(y)\le0$. Then $a$ is a sum of at most $8\mathsf m^2$ elements of $\mathsf Y$.}

\begin{lemma}[Transfer]\label[lemma]{lem:transfer}
Let $A_0\ge1$ be fixed and let $n$ be large. Let $\zeta_1,\dots,\zeta_l$ be real functions on $E$ with $l\le5\log n$, and let $\tau_1,\dots,\tau_l\in\T$. Suppose that $\sum_ix_i\tau_i=0$ for all $x\in\Z^l$ with $\cN_E(\sum_ix_i\zeta_i)<K_0$. Then there is $u\colon E\to\R$ with star sums $0$, with $\norm u_\infty\le C(\log n)^4/K_0$ and $\tn{\sum_eu_e\zeta_i(e)-\tau_i}\le n^{-A_0}$ for all $i$. Here $C$ depends on $A_0$.
\end{lemma}
\begin{proof}
Let $U=\lceil n^{A_0+1}\rceil$, $N=\lceil n^{A_0+2}\rceil$ and $\mathsf A=(\Z/N)^l$. Let $\mathsf Y$ be the set of all $y\in\mathsf A$ for which there is $g\colon E\to\R$ with star sums $0$, $\norm g_\infty\le\frac1{2K_0}$ and $\tn{\frac{y_i}N-\sum_eg_e\zeta_i(e)}\le\frac1U$ for all $i$. Then $\mathsf Y=-\mathsf Y\ni0$. Let $a\in\mathsf A$ with $a_i/N$ nearest to $\tau_i$. A character of $\mathsf A$ has the form
$\chi(y)=\exp(\frac{2\pi\ii}N\sum x_iy_i)$ with integers $\abs{x_i}\le\frac N2$.

If $\abs{x_i}\ge U$ for some $i$, let $y_i$ be an integer nearest to $N/(2x_i)$ and let the other coordinates be $0$. Then $\abs{y_i/N}\le\frac1{2U}+\frac1{2N}\le\frac1U$. So $y\in\mathsf Y$ with $g=0$. Since $\abs{\frac{x_iy_i}N-\frac12}\le\frac{\abs{x_i}}{2N}\le\frac14$, we have $\Real\chi(y)\le0$.

Let all $\abs{x_i}<U$ and $\varrho=\cN_E(\sum x_i\zeta_i)\ge K_0$. By \eqref{eq:duality} there is $g$ with star sums $0$, $\norm g_\infty\le\frac1{2\varrho}\le\frac1{2K_0}$ and $\sum_eg_e\sum_ix_i\zeta_i(e)=\frac12$. Let $y_i$ be an integer nearest to $N\sum_eg_e\zeta_i(e)$. Then $y\in\mathsf Y$, and $\frac1N\sum x_iy_i$ differs from $\frac12$ by at most $\frac{lU}{2N}\le\frac14$. So $\Real\chi(y)\le0$.

In the remaining case $\sum x_i\tau_i=0$, so $\tn{\frac1N\sum x_ia_i}\le\frac{lU}{2N}\le\frac14$ and $\Real\chi(a)\ge0$. By the statement quoted above $a$ is a sum of at most $8\mathsf m^2$ elements of $\mathsf Y$, where $\mathsf m\le C(\log n)^2$. Let $u$ be the sum of the corresponding functions. The errors are at most $\frac{8\mathsf m^2}U+\frac1{2N}\le n^{-A_0}$.
\end{proof}

\begin{lemma}\label[lemma]{lem:index}
Let $n$ be large. Then $\norm x_\infty\le n^{8d_0+5}\cN_E(x\cdot w)$ for all $x\in\R^d$.
\end{lemma}
\begin{proof}
Suppose this fails for some $x$. We may assume $\norm x_\infty=1$. Choose an integer $1\le j\le n^{8d_0}$ and $a\in\Z^d$ with $\norm{jx-a}_\infty\le n^{-8}$. Then $a\ne0$. As in the proof of \eqref{eq:antecedent}, $\cN_E(a\cdot w)\le n^{-5}+dn^{-6}<n^{-2}$. So $a\cdot w$ is additive by \cref{lem:discrete}. Its star sums are $0$, so $a\cdot w=0$. This contradicts the linear independence of the columns.
\end{proof}

\begin{lemma}\label[lemma]{lem:realweight}
For large $n$ there is $p\colon\Om\to\R$ that vanishes outside $E$, has star sums $k$, satisfies $\frac{2k}{5n}\le p_e\le\frac{8k}{5n}$ on $E$, and
\[
   \sum_ep_ew_i(e)\equiv k\,\mathsf T(\theta_i)\pmod1\ (i\le d),\qquad\Big\lVert\sum_ep_ev_j(e)-k\,\mathsf T(\kappa_j)\Big\rVert\le n^{-3.5}\ (j\le L) .
\]
\end{lemma}
\begin{proof}
Apply \cref{lem:transfer} with $A_0=8d_0+12$ to the functions $v_1,\dots,v_L,w_1,\dots,w_d$ and to the numbers $\tau=k\,\mathsf T(\cdot)-\sum_e\bar p_e(\cdot)(e)$, formed with the corresponding phases. Its hypothesis holds by \cref{lem:exacttest}, since $\mathsf T$ is a homomorphism. We get a function $u$ with $\norm u_\infty\le C(\log n)^4\frac kn n^{-b/22}$. The congruences hold for
$\bar p+u$ up to $n^{-A_0}$. Let $\epsilon_i\in\R$, $\abs{\epsilon_i}\le n^{-A_0}$, be the remaining errors for $w_1,\dots,w_d$, so that $\sum_e(\bar p_e+u_e)w_i(e)+\epsilon_i\equiv k\,\mathsf T(\theta_i)$. By \cref{lem:index} the linear form $x\cdot w\mapsto\sum x_i\epsilon_i$ on $\spn(w_1,\dots,w_d)$ is bounded by $dn^{-A_0}n^{8d_0+5}\cN_E(x\cdot w)\le n^{-6}\cN_E(x\cdot w)$.
As in the proof of \cref{lem:weights}, the Hahn--Banach theorem gives $u'\colon E\to\R$ with star sums $0$, $\norm{u'}_\infty\le n^{-6}$ and $\sum_eu'_ew_i(e)=\epsilon_i$. Put $p=\bar p+u+u'$ on $E$. The congruences for the $v_j$ hold up to $n^{-A_0}+n^2\cdot n^{-6}\le n^{-3.5}$. The bounds for $p$ follow from \cref{lem:pbar}, since $\norm{u+u'}_\infty$ is smaller than $\frac k{100n}$.
\end{proof}

The next lemma extends the exact congruences to all small lifts in the real span of the columns. It is here that the maximality of the list is used.

\begin{lemma}\label[lemma]{lem:allcongruences}
Let $n$ be large, $p$ as in \cref{lem:realweight}, and $x\in[-\frac12,\frac12]^d$. If $z=x\cdot w$ is a lift of a phase $\kappa$, then $\sum_ep_ez_e\equiv k\,\mathsf T(\kappa)\pmod1$.
\end{lemma}
\begin{proof}
\emph{An approximate congruence.} Apply \cref{prop:final}(i) with $s=\frac x2$. The left side of \eqref{eq:extension} is $0$. So $\kappa$ is near a word $\sum_j\varepsilon_j\varphi_j$. Both $z$ and $\sum_j\varepsilon_j\delta_j$ are small lifts. By (F4) they have the same image under $\pi$, that is $z=\sum_j\varepsilon_jv_j$. So $\kappa$ and $\sum_j\varepsilon_j\kappa_j$ have the same lift. Their difference has the lift $0$, and
\cref{lem:total} gives $\mathsf T(\kappa)=\sum_j\varepsilon_j\mathsf T(\kappa_j)$. By \cref{lem:realweight}
\begin{equation}\label{eq:approx}
   \Big\lVert\sum_ep_ez_e-k\,\mathsf T(\kappa)\Big\rVert\le L\,n^{-3.5}\le n^{-3} .
\end{equation}

\emph{A multiple.} We claim that there is an integer $1\le g\le Cn$ such that $g\,z$ is an integral combination of $w_1,\dots,w_d$. For $0\le j\le Cn$ consider $z^{(j)}=jz-\sum_i[jx_i]w_i$, where $[\cdot]$ is a nearest integer. It is a lift of a phase, and $\norm{z^{(j)}}_\infty\le dn^{-4\omega}$. So the cost of this phase is at most $n^{2-3\omega}$. By (F3) two of these phases are near, if $C$ is large. By (F4) the difference of the
corresponding functions is additive. Its star sums are $0$, so it vanishes. The difference of the two indices is $g$.

\emph{Conclusion.} Let $gz=\sum_ia_iw_i$ with $a_i\in\Z$. Then $g\kappa$ and $\sum_ia_i\theta_i$ have the same lift, and as above $g\,\mathsf T(\kappa)=\sum_ia_i\mathsf T(\theta_i)$. By \cref{lem:realweight} $g\sum_ep_ez_e=\sum_ia_i\sum_ep_ew_i(e)\equiv k\,g\,\mathsf T(\kappa)$. Let $\varrho\in\R$ represent $\sum_ep_ez_e-k\,\mathsf T(\kappa)$, with $\abs\varrho\le n^{-3}$ by \eqref{eq:approx}. Then $g\varrho$ is an integer and
$\abs{g\varrho}<1$. So $\varrho=0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:oddweights}]
Take $p$ from \cref{lem:realweight}. Let $\tilde\lambda_i\in\R^V$ represent the phase $\theta_i$ and let $c_i=\tilde\lambda_i(\cdot)-w_i$, which is integral on $E$. We look for $q\colon E\to\Z$ with
\begin{equation}\label{eq:system}
   \sum_{e\ni v}q_e=k\quad(v\in V),\qquad\sum_eq_ec_i(e)=\mathsf M_i:=\sum_ep_ec_i(e)\quad(i\le d) .
\end{equation}
The numbers $\mathsf M_i$ are integers, since $\mathsf M_i=k\sum_v\tilde\lambda_{i,v}-\sum_ep_ew_i(e)$ by \eqref{eq:exchange}, and this is $0$ modulo $1$ by \cref{lem:realweight}.

The set of all vectors of left sides of \eqref{eq:system}, for $q\in\Z^E$, is a subgroup of $\Z^{V}\times\Z^d$. An element of this group belongs to the subgroup if and only if every character that is trivial on the subgroup is trivial at the element, because the characters of a finitely generated abelian group separate its points. A character is given by $\eta\in\T^V$ and $x\in\T^d$, and we represent $x$ by a vector in $[-\frac12,\frac12]^d$. It is trivial on
the subgroup if and only if $\eta(e)+\sum_ix_ic_i(e)\equiv0$ for all $e\in E$. Let $\kappa=\eta+\sum_ix_i\tilde\lambda_i$, reduced modulo $1$. Then this condition says that $x\cdot w$ is a lift of $\kappa$ on $E$. The value of the character at the right side of \eqref{eq:system} is
\[
   k\sum_v\eta_v+\sum_ix_i\mathsf M_i\equiv k\,\mathsf T(\kappa)-\sum_ix_i\sum_ep_ew_i(e)\equiv0\pmod1
\]
by \cref{lem:allcongruences}. So \eqref{eq:system} has an integral solution $q$. Extend it by $0$. As $p-q$ has star sums $0$, $\sum(p-q)w_i=\sum(p-q)\tilde\lambda_i(\cdot)-\sum(p-q)c_i=0$.
\end{proof}

The assumption that $n$ is odd was used only in \cref{lem:parity,lem:total}. No assumption on $k$ was needed. For even $n$ and the table of $\Z_n$ there is an exact phase $\kappa$ with $\mathsf T(\kappa)=\frac12$, and then \eqref{eq:system} has no solution for odd $k$.

\section{End of the proofs, and questions}\label{sec:end}

\begin{proof}[Proof of \cref{thm:even}]
Let $\zeta$ be the constant of \cref{thm:small}, and let $n$ be even and large. Let $k$ be even with $0\le k\le\frac n2$. If $k\le n^\zeta$ use \cref{thm:small}. If $k\ge n^\zeta$ use \cref{thm:middle} with $b=\zeta$. If $\frac n2<k\le n$, then $n-k$ is even and smaller than $\frac n2$, and the complement of an $(n-k)$-plex is a $k$-plex.
\end{proof}

\begin{proof}[Proof of \cref{thm:odd}]
Let $n$ be odd and large in terms of $b$. The argument above gives a $k$-plex for every even $k\le\frac n2$, since \cref{thm:small,thm:middle} hold for all orders. \Cref{thm:middle} gives a $k$-plex for every odd $k$ with $n^b\le k\le\frac n2$. Let $\frac n2<k\le n$. If $k$ is odd, then $n-k$ is even and smaller than $\frac n2$. If $k$ is even and $k\le n-n^b$, then $n-k$ is odd and $n^b\le n-k<\frac n2$. In both cases we take
complements.
\end{proof}

There is no circularity in the choice of the constants. The number $\zeta$ is absolute, and it is fixed before \cref{thm:middle} is applied.

\subsection*{Questions}
\begin{enumerate}
\item \emph{Odd degrees in even order.} For which odd $k$ does a given large Latin square of even order have a $k$-plex? By \eqref{eq:pula} there is an integral weight with star sums $k$ for one odd $k$ if and only if there is one for every odd $k$. The existence of such a weight is necessary, but not sufficient: the squares of Egan and Wanless~\cite{EW}
mentioned in \cref{sec:restrictions} have no $k$-plex for odd $k<\lfloor n/4\rfloor$, although they have plexes of other odd degrees. What is the right condition?

\item \emph{Small odd degrees in odd order.} Can the condition $k\ge n^b$ in \cref{thm:odd}(ii) be weakened to $k\ge3$? The case $k=1$ is Ryser's conjecture. In our proof the lower bound on $k$ comes from the selection and from the halving lemma, and the disjoint duplexes of \cref{sec:small} do not help for odd degrees.

\item \emph{Disjoint duplexes.} Wanless conjectured that a Latin square of order $n$ contains $\lfloor\frac n2\rfloor$ pairwise disjoint duplexes~\cite[Conjectures~2 and~3]{Wanless}. Our plexes of degree $k\ge n^\zeta$ do not come with a partition into duplexes. Does every large square contain $cn$ pairwise disjoint duplexes, for some constant $c>0$?

\item \emph{A uniform method.} For $k\le n^\zeta$ and for larger $k$ we use different arguments, and the value of $\zeta$ is extremely small. Is there one proof for all even $k$? The halving lemma needs at least that $\ee^{-cm}$ is small compared with a power of $n$, where $m$ is the degree. So it cannot be used for degrees below a multiple of $\log n$.

\item \emph{Counting.} How many $k$-plexes does a Latin square of order $n$ contain at least, for $n^b\le k=o(n)$? For $k$ proportional to $n$ the logarithm of the number is determined up to a factor $1+o(1)$ in~\cite{VineProper}. We have not tried to extract a count from the halvings.
\end{enumerate}

\section{Formal verification}\label{sec:formal}

\subsection*{What is verified}
\Cref{thm:even,thm:odd} have been proved in Lean \leanversion{} with Mathlib. The names below are in the namespace \leanname{EvenPlexes}. In the formal statements the rows, columns and symbols are numbered by \leanname{Fin n}. A square is a function $L\colon[n]\times[n]\to[n]$ that is injective in each row and in each column, and a $k$-plex is a finite set of pairs
$(i,j)$ with exactly $k$ elements in each row, in each column, and with $L(i,j)=s$ for each $s$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Here & Statement (file, line) & Proof (file, line) \\
\midrule
\cref{thm:even} & \leanname{EvenOrder} (\leanname{Statement}, 42) & \leanname{even_order} (\leanname{Final}, 18) \\
\cref{thm:odd} & \leanname{OddOrder} (\leanname{Statement}, 47) & \leanname{odd_order} (\leanname{FinalOdd}, 18) \\
\cref{thm:small} & \leanname{SmallEven} (\leanname{Statement}, 55) & \leanname{Small.small_even} (\leanname{Small/Main}, 75) \\
\cref{thm:middle}, $k$ even & \leanname{MiddleEven} (\leanname{Statement}, 60) & \leanname{middle_even} (\leanname{Dense/Main}, 36) \\
\cref{thm:middle}, $n,k$ odd & \leanname{MiddleOdd} (\leanname{Statement}, 65) & \leanname{Odd.middle_odd} (\leanname{Odd/Main}, 131) \\
\cref{prop:selection}, $k$ even & \leanname{Selection} (\leanname{Chain}, 59) & \leanname{selection} (\leanname{Select/Main}, 143) \\
\cref{prop:selection}, $n$ odd & & \leanname{Odd.exists_selected_odd} (\leanname{Odd/Main}, 26) \\
\cref{thm:halving} & \leanname{Halving} (\leanname{Interfaces}, 222) & \leanname{halving} (\leanname{Halving/Final}, 76) \\
\cref{prop:descent} & \leanname{Descent} (\leanname{Chain}, 145) & \leanname{descent} (\leanname{Descent/Final}, 12) \\
\cref{thm:PL} & \leanname{PrekopaLeindler} (\leanname{Interfaces}, 40) & \leanname{prekopaLeindler} (\leanname{Convex/Link}, 17) \\
\cref{lem:gain}, $\sigma=1$ & \leanname{Gain} (\leanname{Interfaces}, 56) & \leanname{gain} (\leanname{Convex/Link}, 19) \\
\cref{lem:parity} & & \leanname{Odd.Signed.parity} (\leanname{Odd/Parity}, 100) \\
\cref{lem:total} & & \leanname{Odd.total} (\leanname{Odd/Total}, 47) \\
\cref{prop:oddweights} & & \leanname{Odd.weights_odd} (\leanname{Odd/Integral}, 185) \\
\bottomrule
\end{tabular}
\end{center}

The formal version of \cref{thm:odd} reads as follows. For every real $b>0$ there is a natural number $n_0$ such that for every odd $n\ge n_0$ and every Latin square $L$ of order $n$ there is a $k$-plex for every even $k$ with $k\le n-n^b$, as an inequality of real numbers, and for every odd $k\le n$ with $n^b\le k$. The existence of the thresholds is proved, and no value is given. The theorems have no
further hypotheses. Their proofs use only the standard axioms of Lean, namely propositional extensionality, choice and the soundness of quotients. The remark that all even degrees in odd order would give a transversal is \leanname{transversal_of_all_even}, and the equivalence of the two parts of \cref{thm:odd} is \leanname{odd_halves}, both in \leanname{Statement}.

The part written for this article has $17\,500$ lines in $101$ files. It imports the formal proofs of \cref{thm:dense} from the development of~\cite{VineProper}, and the selection, the patch and the analytic theorem from that of~\cite{VineDuplex}. The Pr\'ekopa--Leindler inequality was not available in Mathlib. It is proved in the files in every finite dimension, for Borel measurable functions with values in $[0,\infty]$. \leanavailability

\leanaudit{} The remarks, the questions and the statements on earlier work in this article are not formalized.

\subsection*{Differences between the two proofs}
The formal proof follows the same steps. The constants are often different, and there are some differences in the arguments.
\begin{itemize}
\item \emph{Selection.} The formal proof has no procedure. It considers states that satisfy an invariant, indexed by the length of the list and the number of doublings of the determinant, and it takes a state of maximal index. \leanname{Selection} is stated for $k\le\alpha n$ with some $\alpha>0$; the proof gives $\alpha=1$. The formal structure \leanname{Selected} contains an additional property of the
weight $p$, called \leanname{nearly}, which is not used.
\item \emph{Convexity.} For functions of the form $M(x)\ee^{\alpha x^2/2}$ with different $\alpha$ the formal proof has separate versions of \cref{lem:gain,lem:variance}, in \leanname{Convex/Family}. Here $\sigma$-peaked functions cover all cases.
\item \emph{Halving.} In \leanname{Restore}, the formal version of \cref{lem:closure,lem:gapoff,lem:restore}, the threshold for the closure is $m/(6C)$ instead of $m/(4C)$. The hypothesis that the square is Latin appears in \leanname{Halving} but is not used.
\item \emph{Start.} The basis of integral kernel vectors in \cref{lem:start} is replaced by rational coordinates of $p-q$.
\item \emph{Descent.} The projection in \cref{lem:flat} is bounded by $210$ instead of $23$, and the constant $64$ in \cref{lem:gapR} is replaced by $1200$. All probabilities are finite sums over the exact families.
\item \emph{Small degrees.} The formal proof constructs disjoint duplexes as in \cref{prop:avoid}, but the statement \leanname{SmallEven} only asserts the existence of the $k$-plex, for some $\zeta>0$; the bound $\zeta<\frac1{100}$ is not part of it. The constant $\zeta$ is the exponent $p$ of the third set of exponents in the formal development of~\cite{VineDuplex}, and not $\gamma/10$. Cells of $Y$ are kept away from the tokens by an increase of the loads of their letters.
Instead of repeating the construction of the weights on the smaller domain, the formal proof sets the finished weights to $0$ on $J$, repairs the star sums, and then repeats the transfer.
\item \emph{Odd orders.} \cref{lem:allcongruences} is proved there for $x\in[-1,1]^d$. Several numerical constants in \cref{lem:total} are different.
\end{itemize}

\section*{Use of artificial intelligence}
The author directed the project. Claude Opus 5.6 (Anthropic), used through Claude Code, found the idea of successive exact halvings and the proofs given here, wrote the manuscript, and wrote the Lean formalization. Astra 6.3, used through Codex, had earlier found a first route to the intermediate degrees. The selection of \cref{sec:selection} and the use of moments come from it. Separate sessions of
Claude Opus 5.6 reviewed earlier written versions of the argument for even degrees. No independent expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}